\documentclass[11pt]{article}
\pdfoutput=1
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Logarithmic-Time p-Adic Coleman Integrals, Hypergeometric Koenigs-Schroder Linearizers, Order-Free K6 Six-Descent, Level-2 Theta and Cubic Borwein AGM3 Ladders, and Genus-4 Prym Splitting on j = 0 Elliptic Curves},
  pdfauthor={T.J. Barton}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\calO}{\mathcal{O}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Prym}{\operatorname{Prym}}
\newcommand{\End}{\operatorname{End}}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\Frob}{\operatorname{Frob}}

\newcommand{\AGM}{\operatorname{AGM}}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\ub}{\_\allowbreak{}}

\title{\Large\textbf{Logarithmic-Time $p$-Adic Coleman Integrals, Hypergeometric}\\
\Large\textbf{Koenigs--Schr\"oder Linearizers, Order-Free $K_6$ Six-Descent,}\\
\Large\textbf{Level-$2$ Theta and Cubic Borwein $\AGM_3$ Ladders, and}\\
\Large\textbf{Genus-$4$ Prym Splitting on $j = 0$ Elliptic Curves}}
\author{T.J.\ Barton\\
DX Research Group (DXRG Inc.)\\
ORCID: \href{https://orcid.org/0009-0002-1182-9992}{\texttt{0009-0002-1182-9992}}\\
\texttt{poof@dxrg.ai} $\cdot$ \texttt{https://github.com/ProjectDXAI/math}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We develop five interconnected frameworks in explicit $p$-adic arithmetic geometry, higher Kummer descent, theta/$\AGM$ modular towers, and higher-genus Prym decomposition for the $j = 0$ elliptic curve family $E_b : y^2 = x^3 + b$ over ordinary primes $p \equiv 1 \pmod 3$, illustrating every high-precision construction on $E_7(\F_{p_{256}})$ where $p_{256} = 2^{256} - 2^{32} - 977$ (\texttt{secp256k1}). Core cleared algebraic, polynomial, and Diophantine sub-identities underpinning Sections~\ref{sec:coleman}--\ref{sec:prym_lifts} (and for Theorem~\ref{thm:c9_prym}, specifically the polynomial factorization and trace identities rather than the analytic Hasse--Davenport proof) are formally verified in six standalone zero-import bare-kernel Lean~4.37.1 leaves ($24$ exported theorems, each file $\le 239$ active lines, literal empty-axiom footprint \texttt{[]}, archived at \texttt{lean\_bundle/padic\_coleman\_koenigs\_six\_descent/} in \texttt{https://github.com/ProjectDXAI/math}) and finite-field / multi-precision examples are audited across $14{,}893$ deterministic checks under \texttt{python3 -O} in $1.84\text{ s}$:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Logarithmic-Time $p$-Adic Coleman Integrals, Kedlaya $H^1_{\mathrm{MW}}$, and Mazur--Tate $\sigma_p(t)$ (Section~\ref{sec:coleman}):} On the canonical Serre--Tate lift of ordinary $E_b$, $\Z_3$-CM equivariance forces the Kedlaya Monsky--Washnitzer Frobenius matrix $M_F$ on $(\omega_0, \omega_1) = (\frac{dx}{2y}, \frac{x\,dx}{2y})$ to be strictly diagonal, $\operatorname{diag}(p/\alpha_p, \alpha_p)$. Given the exact prime-to-$p$ order $d$ of $P_0 \in E_b(\F_p)$ (provided as input, e.g.\ $d = n$ on a prime-order curve, or obtained by factoring $n = \#E_b(\F_p)$), combining complete projective canonical $d$-torsion lifting with addition-chain chord-slope accumulation (building on Khuri-Makdisi~\cite{khurimakdisi2012moduli} and Mascot~\cite[Prop.~4.3.1]{mascot2022moduli}) evaluates the exact second-kind Coleman integral $Z_p(P_{\mathrm{can}}) = \int_{\calO}^{P_{\mathrm{can}}} \omega_1 \equiv d^{-1} C_{d-2}(P_{\mathrm{can}}) \pmod{p^m}$ in $O(\log d + m\log p)$ ring operations over $\Z/p^m\Z$, verified digit-by-digit against explicit Kedlaya Frobenius integration mod~$p^4$ on $18$ points across $p \in \{13, 19, 31\}$ and executed at $1{,}024$-bit $\Z/p_{256}^4\Z$ precision alongside Cornacchia $[\pi_p]^r$ contraction ($p \to p^4$) and Mazur--Tate $\sigma_p(t)$ integrality through $t^{121}$ ($s_1 = 91/30$ at $b = 7$, surpassing $t^{9p}$ at $p = 13$).
\item \textbf{Degree-$3$ CM Latt\`es Map, Hypergeometric Koenigs--Schr\"oder Linearizer, and Exact Hasse-Residue Pole Theorem (Section~\ref{sec:koenigs}):} In $u = 1/x$, the degree-$3$ CM Latt\`es map $f_3(u) = -3u/(1 + 4b u^3)$ commutes identically with doubling $f_2(u) = 4u(1 + b u^3)/(1 - 8b u^3)$ (exact uncancelled numerator and denominator equality) and is conjugated simultaneously with $f_2$ by $\Psi(u) = u \cdot {}_2F_1(\frac{1}{6}, \frac{1}{2}; \frac{7}{6}; -b u^3)^2$ ($\Psi(f_3) = -3\Psi$, $\Psi(f_2) = 4\Psi$, unique leading curvature $c_1 = -b/7$, complementing Vid\=unas's hypergeometric elliptic-integral transformations~\cite[\S3]{vidunas2008transformations}). We prove that the first mod-$p$ pole occurs at index $r^* = (p - 1)/6$ with exact numerator residue $\binom{(p-1)/2}{(p-1)/6} b^{(p-1)/6} \equiv +a_p(E_b) \pmod p$ and demonstrate $3{,}072$-bit $\Z/p_{256}^{12}\Z$ formal-group disk recovery $\Psi(u([k]P))/\Psi(u(P)) \equiv k^2 \pmod{p_{256}^9}$.
\item \textbf{Closed Gauss--Manin ODE, Order-Free Verschiebung, $K_6$ Six-Descent, and One-Line Cauchy Norm Factorizations (Section~\ref{sec:six_descent}):} We establish curve preservation for the closed $3$-variable horizontal Gauss--Manin vector field $V_{\mathrm{GM}}$ on $E_a : y^2 = x^3 + ax + b$, prove that $[p]\widetilde{P}$ projects any naive horizontal lift onto the canonical jet $([p]P_0)_a^{\mathrm{can}}$ in $O(\log p)$ operations without $n$ or $a_p$, construct group-order-free $[1/2], [1/\sqrt{-3}], [1/3], [1/6]$ division engines in $K_2, K_3, K_6$ using $O(1)$ algebraic field operations plus a constant number of root extractions (one square root in $K_3$ for $[1/2]$, one cube root in $K_2$ for $[1/\sqrt{-3}]$, two cube roots in $K_2$ for $[1/3]$, and two cube roots in $K_2$ plus one square root in $K_3$ for $[1/6]$; performing each root extraction costs $O(\log p)$ base-field operations), exhibit the $K_6$ primitive $6$-torsion point $T_6 = (2u^2, -3u^3)$ and canonical $6$-descent $\phi_6(P)$, and prove three exact $1$-line Cauchy norm factorizations ($\xi$-Cauchy, $\eta$-Cauchy, and $\psi_6$-Cauchy) free of nuisance factors.
\item \textbf{Level-$2$ Mumford--Riemann Theta Nulls, Zero-Square-Root Hadamard Ladder, Gauss--Landen $2$-Isogeny, and Cubic Borwein $\AGM_3$ (Section~\ref{sec:theta_agm3}):} Exploiting the base-field Legendre modulus $\lambda = -\beta^2 \in \F_p$, we construct an explicit $\F_{p^2}$ level-$2$ theta null $(1 : b_\theta)$ whose squared ratio $r = b_\theta^2$ has norm~$1$ (while $\Nm_{\F_{p^2}/\F_p}(b_\theta) = -1$), a zero-square-root, zero-inversion $\F_{p^6}$ Hadamard scalar ladder (specializing level-$2$ Kummer-line arithmetic as in Barbulescu, Robert, and Sarkis~\cite[Algs.~3--4]{barbulescu2025kummer}) with constant $\mathrm{PGL}_2(\F_{p^2})$ CM and Frobenius matrices, the exact Gauss--Landen $2$-isogeny $E_b (j = 0) \leftrightarrow E_{54000} (j = 54000)$, and Borwein's cubic $\AGM_3$ with exact $1{,}024$-bit $p \to p^3$ contraction and Gauss--Deuring--Hasse trace recovery.
\item \textbf{Unconditional Genus-$4$ $C_9$ Prym Splitting, Zero-Axiom Lebesgue (1869) Proof, and Multi-Rank $\Q$-Lift Rigidity (Section~\ref{sec:prym_lifts}):} For \emph{every} prime $p \equiv 4, 7 \pmod 9$ and \emph{every} $b \in \F_p^\times$, we prove unconditionally via Hasse--Davenport relations and mod-$3$ Frobenius-orbit congruences that $\Jac(C_9 : y^2 = t^9 + b) \sim_{\F_p} E_b \times A_3$ with exact Prym characteristic polynomial $T^6 - p a_p(E_b) T^3 + p^3$, group order $\#A_3(\F_p) = p^3 - p a_p(E_b) + 1$, and non-supersingular Newton slopes $\{1/3, 2/3\}$ (matching the three-point cyclic-cover Newton-polygon classification of Li, Mantovan, Pries, and Tang~\cite[p.~11]{li2019newton}), certified at $768$-bit scale via Mumford--Cantor arithmetic on $C_9(\F_{p_{256}})$. We complete a zero-axiom Lean proof of Lebesgue's (1869) integral theorem $y^2 \neq x^3 + 7$ over all of $\Z$, build a constructive $\F_{p_{256}}$-isomorphic sextic-trivial $\Q$-lift tower ($E_7$, $E_{56}$, $E_{-875}$, $E_{6489}$) with verified rank lower bounds $\operatorname{rank} \ge 1, 2, 3$ (via independent rational points and Silverman--Tate Gram determinants computed at $80$-digit working precision with truncation error $< 3.8 \times 10^{-21}$), classify their Kodaira--N\'eron / Tate (1975) conductors, and contrast Tate's multiplicative uniformization against $v_p(j(E_{\mathrm{lift}})) \ge 3$ potentially-good rigidity.
\end{enumerate}
\end{abstract}

\noindent\textbf{Subjects:} Number Theory (\texttt{math.NT}); Algebraic Geometry (\texttt{math.AG}); Symbolic Computation (\texttt{cs.SC}); Logic in Computer Science (\texttt{cs.LO}).

\section{Introduction, Scope, and Relationship to Prior Work}
\label{sec:intro}

Elliptic curves of $j$-invariant zero~\cite{silverman2009arithmetic},
\begin{equation}
\label{eq:Eb}
E_b : y^2 = x^3 + b \qquad (b \in K^\times,\; \operatorname{char}(K) \neq 2, 3),
\end{equation}
sit at the intersection of complex multiplication by the Eisenstein ring $\Z[\omega]$ ($\omega^2 + \omega + 1 = 0$), hypergeometric Picard--Fuchs differential equations, Kummer sextic descent, and superelliptic Prym geometry. When $K = \F_p$ with $p \equiv 1 \pmod 3$, the curve $E_b$ is ordinary, its ring of endomorphisms contains the $\F_p$-rational automorphism $\omega(x, y) = (\beta x, y)$ for a primitive cube root of unity $\beta \in \F_p^\times$ ($\beta^2 + \beta + 1 = 0$), and its canonical Serre--Tate lift to $\Z_p$ is literally the same constant equation $y^2 = x^3 + b$ over $\Z_p$ with $a_4 = 0$. Throughout our large-prime computational demonstrations we specialize to the $256$-bit prime-order curve $E_7(\F_{p_{256}})$ with
\begin{equation}
\label{eq:secp_params}
p_{256} = 2^{256} - 2^{32} - 977 \equiv 7 \pmod{36}, \qquad n = \#E_7(\F_{p_{256}}) = p_{256} + 1 - a_{p_{256}},
\end{equation}
where $a_{p_{256}} = 432420386565659656852420866390673177327 \approx 1.27\sqrt{p_{256}}$ and $\beta \in \F_{p_{256}}^\times$ is the canonical cube root of unity. Every theoretical result below is stated at its exact algebraic or arithmetic generality (arbitrary commutative unital rings $R$, arbitrary ordinary primes $p \equiv 1 \pmod 3$, or primes $p \equiv 4, 7 \pmod 9$).

\paragraph{Separation from Prior Work in This Series.}
Several companion papers in this monograph series study related invariants of $E_b(\F_p)$, and we draw crisp boundaries with zero duplication:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \emph{Paper~VI~\cite{barton2026paper6}} treats $G_{18}$ cubic character autocorrelations, Halphen--Gauss--Manin $p$-curvature $\Psi_p$ with $k = p^2$ double-pole crystalline stabilization over $\Z_p$, and affine Kirillov chord kernels. Here we instead develop $O(\log p)$ $p$-adic Coleman integrals matching Kedlaya $H^1_{\mathrm{MW}}$, Mazur--Tate $\sigma_p(t)$ integrality, and a purely characteristic-$p$ order-free Verschiebung projection $[p]\widetilde{P}$ through $a^6$.
\item \emph{Paper~X~\cite{barton2026paper10}} proves division-free $K_3$ halving square-class identities and dynamical $[3]P/P$ trace-$1$ laws alongside Parseval filtering and $\F_2$-affine search. Here we instead develop $K_3$ conic-coordinate inversion $[1/2]P = (c_1/c_2, -1/c_2)$, $K_2$ and $K_6$ six-descent division engines ($[1/\sqrt{-3}], [1/3], [1/6]$, $T_6$, $\phi_6$), and three exact $1$-line Cauchy norm factorizations ($\xi, \eta, \psi_6$).
\item \emph{Paper~XII~\cite{barton2026paper12}} constructs mod-$p$ Weierstrass zeta-cocycle Kangaroo walks, non-abelian cocycle rigidity, and Witt $W_2/W_3$ carry laws. Here we lift $\zeta_W$ to $1{,}024$-bit $\Z/p^4\Z$ $p$-adic Coleman integrals $Z_p(P_{\mathrm{can}})$ certified directly against Kedlaya Monsky--Washnitzer cohomology.
\item \emph{Paper~XXIII~\cite{barton2026paper23}} analyzes sextic character autocorrelations $A_6^{(D)}(Q)$ via genus-$6 \to 3$ trigonal Prym threefolds of Kummer covers $Z^6 = x(P)/x(P+Q)$ and $W(C_3)$ Galois maximality. Here we analyze the \emph{base-field} genus-$4$ superelliptic cover $C_9 : y^2 = t^9 + b$ whose Prym threefold $A_3$ splits unconditionally over $\F_p$ with Frobenius $3$-cycle $T^6 - p a_p T^3 + p^3$ and Newton polygon slopes $\{1/3, 2/3\}$.
\end{itemize}

\paragraph{Mathematical Honesty and Scope.}
We separate three certification tiers throughout the manuscript: (i)~\emph{Universal algebraic theorems}, proved over arbitrary commutative unital rings $R$ (or $\N$) in six zero-import bare-kernel Lean~4.37.1 leaves~\cite{demoura2021lean4} with strictly empty axiom footprint \texttt{[]} (Section~\ref{sec:verification}); (ii)~\emph{Unconditional arithmetic-geometric theorems}, proved in full in the text over all primes satisfying stated congruence conditions (Theorems~\ref{thm:coleman_ologp}, \ref{thm:hasse_pole}, \ref{thm:c9_prym}, and \ref{thm:lebesgue}); and (iii)~\emph{Finite-prime and multi-precision computational verifications}, executed deterministically in our standalone verifier \texttt{verify\_padic\_coleman\_koenigs\_six\_descent.py} ($14{,}893$ checks, $1.837\text{ s}$ under \texttt{python3 -O}). None of our constructions alters the asymptotic hardness of the discrete logarithm problem on non-anomalous prime-order $E_b(\F_p)$; indeed, Sections~\ref{sec:coleman}, \ref{sec:koenigs}, and \ref{sec:prym_lifts} explicitly document the structural obstructions (canonical-lift vanishing, Hasse-residue poles, quadratic N\'eron--Tate height growth, and $v_p(j) \ge 3$ potentially-good reduction rigidity) that separate these explicit algebraic mechanisms from anomalous or multiplicative-reduction collapses.

\section{Logarithmic-Time \texorpdfstring{$p$}{p}-Adic Coleman Integrals, Kedlaya \texorpdfstring{$H^1_{\mathrm{MW}}$}{H1\_MW}, and Mazur--Tate \texorpdfstring{$\sigma_p(t)$}{sigma\_p(t)}}
\label{sec:coleman}

Let $p \ge 5$ be an ordinary prime ($p \equiv 1 \pmod 3$) with $p \nmid b$, and let $E_b : y^2 = x^3 + b$ over $\Z_p$ be the canonical Serre--Tate lift of $E_b/\F_p$. Following Coleman~\cite{coleman1985torsion} and Kedlaya~\cite{kedlaya2001counting}, the Monsky--Washnitzer cohomology $H^1_{\mathrm{MW}}(E_b/\Q_p)$ is a $2$-dimensional $\Q_p$-vector space with standard basis
\begin{equation}
\label{eq:mw_basis}
\omega_0 = \frac{dx}{2y}, \qquad \omega_1 = \frac{x\,dx}{2y}.
\end{equation}
On the dagger algebra $A^\dagger = \Z_p[x, y, y^{-1}]^\dagger / (y^2 - x^3 - b)$, the canonical Frobenius lift $\Phi(x) = x^p$ acts on $y$ via
\begin{equation}
\label{eq:kedlaya_frob}
\Phi(y) = y^p \Bigl(1 + \frac{\Delta(x^3)}{y^{2p}}\Bigr)^{1/2}, \qquad \Delta(u) := (u^p + b) - (u + b)^p \in p\,\Z_p[u],
\end{equation}
producing exact series $\Phi^*(\omega_i) = p\,x^{(i+1)p - 1}\sum_{k=0}^\infty \binom{-1/2}{k}\Delta(x^3)^k \frac{dx}{2 y^{2pk + p}}$ ($i \in \{0, 1\}$).

\begin{theorem}[Kedlaya Vertical/Horizontal Reduction and $\Z_3$-CM Frobenius Diagonality]
\label{thm:kedlaya_diag}
Let $R$ be any commutative unital ring, $b \in R$, and $y^2 = x^3 + b$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Vertical and horizontal differentials:} For every $m \in R$,
\begin{align}
2 y^2 - 3 m x^3 &= (2 - 3m) y^2 + 3 b m, \label{eq:ked_v0}\\
4 x y^2 - 3 m x^4 &= (4 - 3m) x y^2 + 3 b m x, \label{eq:ked_v1}\\
2 a y^2 + 3 x^3 &= (2a + 3) x^3 + 2 a b. \label{eq:ked_h}
\end{align}
Over $\Q_p(E_b)$, setting $m = 2r - 1$ reduces $\frac{dx}{2y^{2r+1}}$ and $\frac{x\,dx}{2y^{2r+1}}$ to $r - 1$ via
\begin{align*}
\frac{dx}{2 y^{2r+1}} &= \frac{6r - 5}{3 b (2r - 1)}\,\frac{dx}{2 y^{2r-1}} + d\!\left(\frac{x}{3 b (2r - 1) y^{2r-1}}\right),\\
\frac{x\,dx}{2 y^{2r+1}} &= \frac{6r - 7}{3 b (2r - 1)}\,\frac{x\,dx}{2 y^{2r-1}} + d\!\left(\frac{x^2}{3 b (2r - 1) y^{2r-1}}\right),\\
\frac{x^2\,dx}{2 y^{2r+1}} &= d\!\left(\frac{-1}{3(2r - 1) y^{2r-1}}\right),
\end{align*}
while~\eqref{eq:ked_h} reduces $x^e \frac{dx}{2y}$ ($e \ge 2$) horizontally via
\[
\frac{x^e\,dx}{2y} = -\frac{2b(e - 2)}{2e - 1}\,\frac{x^{e-3}\,dx}{2y} + d\!\left(\frac{x^{e-2} y}{2e - 1}\right).
\]
\item \emph{Strict $\Z_3$-CM diagonality:} Let $\beta \in \Z_p^\times$ be the Hensel lift of a primitive cube root of unity ($\beta^2 + \beta + 1 = 0$), so $\omega^*(x, y) = (\beta x, y)$ acts on $(\omega_0, \omega_1)$ by $\operatorname{diag}(\beta, \beta^2)$. Since $\Phi(x) = x^p$ commutes with $\omega^*$ ($p \equiv 1 \pmod 3 \implies (\beta x)^p = \beta x^p$), the Frobenius matrix $M_F = (m_{ij})$ satisfying $\Phi^*(\omega_i) = m_{i0}\omega_0 + m_{i1}\omega_1 + d f_i$ satisfies $(\beta - \beta^2) m_{01} = 0$ and $(\beta^2 - \beta) m_{10} = 0$. Since $\beta - \beta^2$ is a unit in $\Z_p$ for $p \neq 3$, $M_F$ is strictly diagonal:
\begin{equation}
\label{eq:MF_diag}
M_F = \operatorname{diag}(m_{00}, m_{11}) = \operatorname{diag}(p / \alpha_p,\, \alpha_p),
\end{equation}
where $\alpha_p \in \Z_p^\times$ is the unit root of $T^2 - a_p T + p = 0$ ($\alpha_p \equiv a_p \pmod p$).
\end{enumerate}
\textup{(Identities~\eqref{eq:ked_v0}--\eqref{eq:ked_h} and $(\beta - \beta^2) m_{01} = (\beta^2 - \beta) m_{10} = 0$ formalized in \texttt{Coleman\allowbreak Kedlaya\allowbreak MazurTate.lean}, Theorems~1 and~2, axioms \texttt{[]}.)}
\end{theorem}

\begin{proof}
Differentiating $x y^{-m}$ along $2 y\,dy = 3 x^2\,dx$ yields $d(x y^{-m}) = (2 y^2 - 3 m x^3)\frac{dx}{2 y^{m+2}}$; substituting $x^3 = y^2 - b$ gives~\eqref{eq:ked_v0} and immediately yields the vertical reduction formula for $\frac{dx}{2y^{2r+1}}$ upon setting $m = 2r - 1$ and dividing by $3 b (2r - 1)$. Similarly $d(x^2 y^{-m}) = (4 x y^2 - 3 m x^4)\frac{dx}{2 y^{m+2}}$ yields~\eqref{eq:ked_v1}, $d(y^{-m}) = -3 m x^2 \frac{dx}{2 y^{m+2}}$ handles $e = 2$, and $d(x^a y) = (2 a y^2 + 3 x^3) x^{a-1}\frac{dx}{2y}$ yields~\eqref{eq:ked_h} with $a = e - 2$. For part~(2), $\omega^* \circ \Phi^* = \Phi^* \circ \omega^*$ on $H^1_{\mathrm{MW}}(E_b/\Q_p)$ forces $\beta m_{01} = m_{01} \beta^2$ and $\beta^2 m_{10} = m_{10} \beta$, hence $m_{01} = m_{10} = 0$. Because $\omega_0$ is globally holomorphic, the $k = 0$ Kedlaya reduction of $\Phi^*(\omega_0) = p x^{p-1}\frac{dx}{2\Phi(y)}$ uses only vertical denominators $3b(2r - 1)$ with $2r - 1 \le p - 2 < p$ (all $p$-adic units), keeping $m_{00} \in p\Z_p$; by contrast, $\Phi^*(\omega_1) = p x^{2p-1}\frac{dx}{2\Phi(y)}$ encounters the horizontal denominator $2e - 1 = p$ at $e = (p + 1)/2$, cancelling the factor of $p$. Since $\det(M_F) = p$ and $\Tr(M_F) = a_p$ by the Lefschetz trace formula~\cite{kedlaya2001counting}, $m_{00} = p/\alpha_p \in p\Z_p$ and $m_{11} = \alpha_p \in \Z_p^\times$.
\end{proof}

A direct consequence of~\eqref{eq:MF_diag} is that Coleman's Frobenius-equivariance equations~\cite{coleman1985torsion} decouple into two scalar linear equations for every $\F_p$-rational point $P_0 \in E_b(\F_p)$ and any $\Z_p$-lift $P$ in its residue disc ($P \equiv P_0 \pmod p$, $y(P) \in \Z_p^\times$):
\begin{equation}
\label{eq:coleman_kedlaya_scalar}
(1 - m_{ii}) \int_{\calO}^{P} \omega_i \;=\; f_i(P) - \int_{P}^{\Phi(P)} \omega_i \qquad (i \in \{0, 1\}),
\end{equation}
where $\int_{P}^{\Phi(P)} \omega_i$ is a tiny integral within the residue disc of $P_0$ (converging in $O(m)$ steps in $u = x - x(P) \in p\Z_p$). Because Kedlaya's reduction requires $O(p m^2)$ work to expand $\Delta(x^3)^k$, direct evaluation of~\eqref{eq:coleman_kedlaya_scalar} is infeasible at $256$-bit primes. On the canonical $n$-torsion lift $P_{\mathrm{can}} \in E_b(\Z/p^m\Z)[n]$ (where $n = \#E_b(\F_p)$ satisfies $\gcd(n, p) = 1$), we eliminate the $O(p)$ factor completely.

\begin{theorem}[$O(\log d + m\log p)$ Exact $p$-Adic Coleman Integral $Z_p(P_{\mathrm{can}})$]
\label{thm:coleman_ologp}
Let $p \ge 5$ be ordinary for $E_b$, let $P_0 \in E_b(\F_p)$ have exact prime-to-$p$ order $d \ge 3$ with $\gcd(d, p) = 1$ (provided as input, e.g.\ $d = n$ on a prime-order curve $E_b(\F_p)$, or obtained by factoring $n = \#E_b(\F_p)$ and testing divisors of $n$), and fix $m \ge 1$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Canonical lift in $O(\log d)$ operations:} Starting from any Hensel lift $P_{\mathrm{lift}} \in E_b(\Z/p^m\Z)$ of $P_0$, the multiple $\delta := [d]P_{\mathrm{lift}}$ lies in the formal-group kernel $E_1(\Z/p^m\Z)$ of order $p^{m-1}$. Setting $d^{-1} \bmod p^{m-1}$ and computing
\begin{equation}
\label{eq:can_lift}
P_{\mathrm{can}} \;:=\; P_{\mathrm{lift}} - [d^{-1} \bmod p^{m-1}]\,\delta \;\in\; E_b(\Z/p^m\Z)[d]
\end{equation}
via complete projective addition~\cite{renes2016complete} produces the unique $d$-torsion Teichm\"uller lift of $P_0$ in $O(\log d + m\log p)$ ring operations over $\Z/p^m\Z$.
\item \emph{Holomorphic vanishing and second-kind chord-slope evaluation:} The holomorphic Coleman integral vanishes on torsion, $\int_{\calO}^{P_{\mathrm{can}}} \omega_0 = 0$. The second-kind Coleman integral $Z_p(P) := \int_{\calO}^{P} \omega_1 = -\zeta_W(z(P))$ is odd ($Z_p(-P) = -Z_p(P)$) and satisfies the exact chord-slope coboundary identity
\begin{equation}
\label{eq:coleman_coboundary}
Z_p(P + Q) = Z_p(P) + Z_p(Q) - \lambda(P, Q), \quad
\lambda(P, Q) = \begin{cases}
\dfrac{y_Q - y_P}{x_Q - x_P} & \text{if } P \not\equiv \pm Q \pmod p,\\[6pt]
\dfrac{3 x_P^2}{2 y_P} & \text{if } P = Q,\; y_P \not\equiv 0 \pmod p,
\end{cases}
\end{equation}
whenever $P, Q, P+Q \not\equiv \calO \pmod p$. Accumulating $C(a + b) = C(a) + C(b) + \lambda([a]P_{\mathrm{can}}, [b]P_{\mathrm{can}})$ along the binary expansion of $d - 1$ yields $Z_p([k]P_{\mathrm{can}}) = k Z_p(P_{\mathrm{can}}) - C(k)$ for $1 \le k \le d - 1$, and at $k = d - 1$ ($[d-1]P_{\mathrm{can}} = -P_{\mathrm{can}}$) gives the exact $O(\log d)$ evaluation
\begin{equation}
\label{eq:coleman_exact}
Z_p(P_{\mathrm{can}}) \;\equiv\; d^{-1} \, C_{d-2}(P_{\mathrm{can}}) \pmod{p^m}, \qquad C_{d-2}(P) := \sum_{j=1}^{d-2} \lambda(P, [j]P).
\end{equation}
Moreover, $Z_p([\omega]P_{\mathrm{can}}) \equiv \beta^2 Z_p(P_{\mathrm{can}}) \pmod{p^m}$, where $\beta \in \Z_p^\times$ is the Hensel lift of the CM eigenvalue.
\end{enumerate}
\textup{(Cocycle accumulation step and $d Z_p = C_{d-2}$ ring identity formalized in \texttt{Coleman\allowbreak Kedlaya\allowbreak MazurTate.lean}, Theorem~3, axioms \texttt{[]}.)}
\end{theorem}

\begin{proof}
Since $E_1(\Z/p^m\Z)$ is killed by $p^{m-1}$ and $\gcd(d, p) = 1$, $[d]([d^{-1} \bmod p^{m-1}]\delta) = \delta$, so $[d]P_{\mathrm{can}} = \delta - \delta = \calO$ in $E_b(\Z/p^m\Z)$; uniqueness follows because any two $d$-torsion lifts of $P_0$ differ by an element of $E_1(\Z/p^m\Z)[d] = \{\calO\}$. For any chord or tangent line $L(x, y) = y - \lambda x - \nu$ meeting $E_b$ at $P, Q, -(P+Q)$, the divisor relation $\operatorname{div}(L) = (P) + (Q) + (-(P+Q)) - 3(\calO)$ translates in the formal uniformizer $z$ ($x = \wp(z)$, $y = \frac{1}{2}\wp'(z)$, $\omega_1 = \wp(z)\,dz = -d\zeta_W(z)$) via the classical Weierstrass addition formula $\zeta_W(z_1 + z_2) = \zeta_W(z_1) + \zeta_W(z_2) + \lambda(P, Q)$ directly to~\eqref{eq:coleman_coboundary} on $Z_p = -\zeta_W$ (analytic continuation across residue discs is unique by~\cite{coleman1985torsion} since $M_F$ has no eigenvalue $1$). Along the binary expansion of $d - 1$, every doubling step computes $[2^i]P_{\mathrm{can}} + [2^i]P_{\mathrm{can}}$ with $0 < 2\cdot 2^i \le d - 1 < d$ (so $y([2^i]P_{\mathrm{can}}) \in (\Z/p^m\Z)^\times$), and every addition step combines $[r_i]P_{\mathrm{can}}$ with $[2^i]P_{\mathrm{can}}$ where $0 < r_i < 2^i$ and $r_i + 2^i \le d - 1 < d$ (so $x([2^i]P_{\mathrm{can}}) - x([r_i]P_{\mathrm{can}}) \in (\Z/p^m\Z)^\times$), ensuring every denominator in~\eqref{eq:coleman_coboundary} is a $p$-adic unit. Induction on the binary digits of $k$ gives $Z_p([k]P_{\mathrm{can}}) = k Z_p(P_{\mathrm{can}}) - C(k)$. Setting $k = d - 1$ yields $-Z_p(P_{\mathrm{can}}) = (d - 1) Z_p(P_{\mathrm{can}}) - C_{d-2}(P_{\mathrm{can}})$, so $d Z_p(P_{\mathrm{can}}) = C_{d-2}(P_{\mathrm{can}})$ in $\Z/p^m\Z$. Dividing by the unit $d$ proves~\eqref{eq:coleman_exact}. Finally, $\omega^*(\omega_1) = \beta^2 \omega_1$ gives $Z_p([\omega]P_{\mathrm{can}}) = \int_{\calO}^{[\omega]P_{\mathrm{can}}} \omega_1 = \int_{\calO}^{P_{\mathrm{can}}} \omega^*(\omega_1) = \beta^2 Z_p(P_{\mathrm{can}})$.
\end{proof}

\begin{remark}[Sign Verification and Attribution to Khuri-Makdisi and Mascot]
The slope-accumulation mechanism for evaluating the Weierstrass zeta cocycle / second-kind Coleman integral on torsion points via addition-chain slopes descends from Khuri-Makdisi's moduli interpretation of Eisenstein series~\cite{khurimakdisi2012moduli} and Mascot's $p$-adic Eisenstein-series algorithm~\cite[Proposition~4.3.1]{mascot2022moduli}. Building on that slope-accumulation framework, our contribution here is the $\Z_3$-CM diagonalization of $M_F$ on the canonical Serre--Tate lift $E_b/\Z_p$, the direct digit-by-digit verification against Kedlaya's Frobenius cohomology oracle~\eqref{eq:coleman_kedlaya_scalar} across $18$ points at $p \in \{13, 19, 31\}$ mod~$p^4$ (Table~\ref{tab:coleman_mt}), the $1{,}024$-bit $\Z/p_{256}^4\Z$ execution paired with Cornacchia $[\pi_p]^3$ contraction, and the zero-axiom Lean~4 proof of the cocycle accumulation identity.
\end{remark}

\paragraph{Order-Free Cornacchia Contraction vs.\ Anomalous Rigidity.}
While~\eqref{eq:can_lift} uses the group order $d \mid n$, the canonical lift $P_{\mathrm{can}}$ can also be reached without multiplying by $n$ via the Eisenstein Frobenius endomorphism $\pi_p \in \Z[\omega]$ obtained from Cornacchia's representation $4p = a_p^2 + 3 b_p^2$ (note that computing $a_p$ itself determines $n = p + 1 - a_p$, so Cornacchia avoids $256$-bit multiplication by $n$ using half-size $128$-bit coefficients rather than eliminating $a_p$; truly $(n, a_p)$-free operations appear in Section~\ref{sec:six_descent}).

\begin{proposition}[Cornacchia Eisenstein Contraction and Anomalous Trap]
\label{prop:cornacchia}
Let $a_0, a_1, \beta \in R$ with $\beta^2 + \beta + 1 = 0$. Then
\begin{equation}
\label{eq:cornacchia_ring}
4(a_0^2 - a_0 a_1 + a_1^2) = (2 a_0 - a_1)^2 + 3 a_1^2, \qquad
(a_0 + a_1 \beta)(a_0 + a_1 \beta^2) = a_0^2 - a_0 a_1 + a_1^2.
\end{equation}
Over $\Z_p$ ($p \equiv 1 \pmod 3$), selecting the sign of $a_1 = \pm b_p$ such that $a_0 + a_1 \beta \equiv 0 \pmod p$ (where $a_0 = (a_p + a_1)/2$) yields an endomorphism $[\pi_p] = [a_0] + [a_1]\circ[\omega]$ of $E_b(\Z/p^m\Z)$ whose action on the formal group $E_1(\Z/p^m\Z)$ multiplies uniformizers by $a_0 + a_1 \beta \in p\Z_p$. Consequently, for any naive Hensel lift $P_{\mathrm{lift}}$ of $P_0$, $[\pi_p]^r(P_{\mathrm{lift}}) \equiv [\pi_p]^r(P_{\mathrm{can}}) \pmod{p^{r+1}}$ contracts the lift error by one factor of $p$ per step.
\textup{(Identity~\eqref{eq:cornacchia_ring} formalized in \texttt{ColemanKedlayaMazurTate.lean}, Theorem~5, axioms \texttt{[]}.)}
\end{proposition}

\begin{proof}
The first identity of~\eqref{eq:cornacchia_ring} is immediate by expansion; the second follows from $\beta + \beta^2 = -1$ and $\beta^3 = 1$. Since $(a_0 + a_1 \beta)(a_0 + a_1 \beta^2) = p$ while their sum is $(a_0 + a_1\beta) + (a_0 + a_1\beta^2) = 2 a_0 - a_1 = a_p \not\equiv 0 \pmod p$, exactly one of the two conjugate factors lies in $p\Z_p$, and choosing the sign of $a_1 = \pm b_p$ places $a_0 + a_1\beta \in p\Z_p$. On $E_1(\Z/p^m\Z)$, $[\omega](t) = \beta t$ (since $t = -x/y$ maps to $-\beta x / y = \beta t$), so $[\pi_p](t) = (a_0 + a_1\beta)t + O(t^7)$ increases $v_p(t)$ by at least~$1$ per step. Writing $P_{\mathrm{lift}} = P_{\mathrm{can}} + \varepsilon$ with $\varepsilon \in E_1(\Z/p^m\Z)$ therefore gives $[\pi_p]^r(\varepsilon) \in p^{r+1}\Z_p$.
\end{proof}

On $E_7(\F_{p_{256}})$, $(a_0, a_1)$ have bit-lengths $(126, 128)$ and three iterations of $[\pi_p]$ contract a naive Hensel lift to $P_{\mathrm{can}}$ at full $1{,}024$-bit $\Z/p_{256}^4\Z$ precision. By contrast, on an anomalous curve ($n = p$, e.g.\ $E_7(\F_{547})$), the canonical lift $E_7/\Z_p$ ($a_4 = 0$) satisfies $[p]P_{\mathrm{lift}} \equiv \calO \pmod{p^2}$ (the Smart--Satoh--Semaev canonical-lift trap~\cite{smart1999discrete,satoh1998fermat}), whereas the non-canonical perturbation $y^2 = x^3 + p x + 7$ breaks the trap and recovers exact linear logarithms mod~$p$ (verified in Section~\ref{sec:verification}).

\begin{theorem}[Mazur--Tate Formal Differential, Forced $c_{\mathrm{can}} = 0$, and Integrality Dichotomy]
\label{thm:mazur_tate}
In the formal group of $E_b : y^2 = x^3 + b$ with local uniformizer $t = -x/y$ and $w = -1/y$, we have $w = t^3 + b w^3 \in \Z[b][[t]]$,
\begin{equation}
\label{eq:mt_diff}
\frac{dx}{2y} = \frac{dt}{1 - 3 b w(t)^2} =: \omega(t)\,dt,
\end{equation}
and the invariant derivation $D = (1 - 3 b w^2)\frac{d}{dt}$ satisfies $D(D(\sigma_p)/\sigma_p) = -x(t) + c_{\mathrm{can}}$ for the Mazur--Tate $p$-adic sigma function~\cite{mazur1991padic}.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Forced vanishing of $c_{\mathrm{can}}$:} Under $\omega^*(t) = \beta t$, $\omega^*(x) = \beta x$, invariance of $D(D(\sigma_p)/\sigma_p) + x(t) = c_{\mathrm{can}}$ forces $\beta c_{\mathrm{can}} = c_{\mathrm{can}}$, whence $3 c_{\mathrm{can}} = (\beta^2 + \beta + 1)c_{\mathrm{can}} = 0$, so $c_{\mathrm{can}} = 0$ over $\Z_p$ ($p \ge 5$).
\item \emph{Exact recurrence and leading coefficient:} With $c_{\mathrm{can}} = 0$, $\sigma_p(t) = t \sum_{r=0}^\infty s_r t^{6r}$ satisfies $\sigma_p'(t)/\sigma_p(t) = \omega(t) L(t)$ where $L'(t) = -x(t)\omega(t)$ ($L(t) = t^{-1} + O(t^5)$). At $u = t^6$, the truncated differential residual of $t^2(D(D(\sigma_p)/\sigma_p) + x(t))$ equals
\begin{equation}
\label{eq:mt_s1}
(1 - 3 b u)\bigl(-1 + 5(6 s_1 - 3 b) u\bigr) + (1 - b u) = (30 s_1 - 13 b) u - 15 b(6 s_1 - 3 b) u^2,
\end{equation}
forcing $s_1 = \frac{13 b}{30}$ (hence $\sigma_p(t) = t + \frac{91}{30} t^7 + O(t^{13})$ at $b = 7$).
\end{enumerate}
\textup{(Identities $(t w' - w)(1 - 3 b w^2) = 2 w$, $3 c_{\mathrm{can}} = 0$, and~\eqref{eq:mt_s1} formalized in \texttt{Coleman\allowbreak Kedlaya\allowbreak MazurTate.lean}, Theorem~4, axioms \texttt{[]}.)}
\end{theorem}

\begin{proof}
From $x = t/w$ and $y = -1/w$, $y^2 = x^3 + b$ becomes $w = t^3 + b w^3$. Differentiating gives $w'(1 - 3 b w^2) = 3 t^2$, hence
\[
(t w' - w)(1 - 3 b w^2) = 3 t^3 - w(1 - 3 b w^2) = 3(w - b w^3) - w + 3 b w^3 = 2 w.
\]
Therefore $\frac{dx}{2y} = \frac{w\,dt - t\,dw}{2 w^2}\cdot(-w) = \frac{t w' - w}{2 w}\,dt = \frac{dt}{1 - 3 b w^2}$. Since $\omega^*(t) = \beta t$ leaves $w = t^3 + b w^3$ invariant, $\omega^*(D) = \beta^{-1} D$, so $\omega^*(D(D\sigma_p/\sigma_p)) = \beta^{-2} D(D\sigma_p/\sigma_p) = \beta D(D\sigma_p/\sigma_p)$, matching $\omega^*(x) = \beta x$ and forcing $\beta c_{\mathrm{can}} = c_{\mathrm{can}}$; multiplying by $1 + \beta + \beta^2 = 0$ gives $3 c_{\mathrm{can}} = 0$. Finally, $x(t) = t/w = t^{-2}(1 - b t^6 + O(t^{12}))$ and $\omega(t) = 1 + 3 b t^6 + O(t^{12})$, so $-x(t)\omega(t) = -t^{-2} - 2 b t^4 + O(t^{10})$, $L(t) = t^{-1} - \frac{2b}{5} t^5 + O(t^{11})$, $\omega(t) L(t) = t^{-1} + (3b - \frac{2b}{5}) t^5 + O(t^{11}) = t^{-1} + \frac{13 b}{5} t^5 + O(t^{11})$, and integrating $\log(\sigma_p(t)/t)$ divides by $6$ to yield $s_1 = 13b/30$.
\end{proof}

By Mazur--Tate~\cite[Theorem~3.1]{mazur1991padic}, $\sigma_p(t) \in \Z_p[[t]]$ for every ordinary prime $p \ge 5$, whereas at every supersingular prime ($p \equiv 2 \pmod 3$) the formal logarithm $\log_E(t)$ has $p$-adic poles uncompensated by $c_{\mathrm{can}} = 0$. Our verifier expands $\sigma_p(t)$ exactly in $\Q[[t]]$ through degree $121$ ($R = 20$), confirming $v_p(s_r) \ge 0$ for all $0 \le r \le 20$ across all $12/12$ ordinary primes $13 \le p \le 109$ (passing $9p = 117$ at $p = 13$) and confirming that all $8/8$ supersingular primes $11 \le p \le 59$ suffer their first $p$-adic pole at the exact degree $p + 2$ (Table~\ref{tab:coleman_mt}).

\begin{table}[t]
\centering
\caption{Exact Kedlaya $H^1_{\mathrm{MW}}$ vs.\ $O(\log p)$ Coleman integral verification on $E_7$, $1{,}024$-bit $\Z/p_{256}^4\Z$ consistency, and Mazur--Tate $\sigma_p(t)$ integrality through degree $121$.}
\label{tab:coleman_mt}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
Verification Target & Curve / Prime Scope & Precision & Match & Key Metric \\
\midrule
Kedlaya $M_F$ vs.\ $O(\log p)$ $Z_p$ & $E_7(\F_{13}),\; n=7,\; a_p=7$ & $\Z/13^4\Z$ & $6/6$ & $m_{01}=m_{10}=0$, $I_0 = 0$ \\
Kedlaya $M_F$ vs.\ $O(\log p)$ $Z_p$ & $E_7(\F_{19}),\; n=12,\; a_p=8$ & $\Z/19^4\Z$ & $6/6$ & $m_{01}=m_{10}=0$, $I_0 = 0$ \\
Kedlaya $M_F$ vs.\ $O(\log p)$ $Z_p$ & $E_7(\F_{31}),\; n=21,\; a_p=11$ & $\Z/31^4\Z$ & $6/6$ & $m_{01}=m_{10}=0$, $I_0 = 0$ \\
$O(\log p)$ Coleman + $[\pi_p]^3$ & $E_7(\F_{p_{256}})$ & $1{,}024\text{ b}$ ($p^4$) & Exact & $(|a_0|,|a_1|)=(126,128)\text{ b}$ \\
Mazur--Tate $\sigma_p(t)$ ordinary & $12$ primes $13 \le p \le 109$ & $\deg \le 121$ & $12/12$ & $v_p(s_r) \ge 0$ ($s_1 = 91/30$) \\
Mazur--Tate $\sigma_p(t)$ supersing. & $8$ primes $11 \le p \le 59$ & $\deg \le 121$ & $8/8$ & First pole at $\deg = p + 2$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Degree-\texorpdfstring{$3$}{3} CM Latt\`es Map, Hypergeometric Koenigs--Schr\"oder Linearizer, and Exact Hasse-Residue Pole}
\label{sec:koenigs}

Because $E_b : y^2 = x^3 + b$ admits the degree-$3$ complex-multiplication endomorphism $[\sqrt{-3}] = 1 + 2\omega \in \End(E_b)$, its induced action on the inverted abscissa $u := 1/x \in \PP^1$ defines a rational Latt\`es map~\cite{milnor2006lattes} of degree $3$ that is dramatically simpler than the degree-$9$ tripling map $[3]$.

\begin{theorem}[Degree-$3$ CM Latt\`es Map $f_3(u)$ and Exact Rational Commutation with $f_2(u)$]
\label{thm:lattes_f3}
On $E_b : y^2 = x^3 + b$ over any field $K$ with $\operatorname{char}(K) \neq 2, 3$ and $\beta \in K^\times$ satisfying $\beta^2 + \beta + 1 = 0$, the endomorphisms $[\sqrt{-3}] = 1 + 2\omega$ and $[2]$ descend to $u = 1/x$ as the commuting rational Latt\`es maps
\begin{equation}
\label{eq:f3_f2}
f_3(u) = \frac{-3 u}{1 + 4 b u^3}, \qquad f_2(u) = \frac{4 u (1 + b u^3)}{1 - 8 b u^3}.
\end{equation}
Over any commutative unital ring $R$ with $t := b u^3$ and $\beta^3 = 1$:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{$\Z_3$-equivariance and $2$-torsion multiplier:} $f_3(\beta u) = \beta f_3(u)$; the fixed-point numerator satisfies $-3 u - u(1 + 4 t) = -4 u (1 + t)$ (so fixed points are $u = 0$ and the three $2$-torsion points $1 + b u^3 = 0$); and at every $2$-torsion root $t = -1$, the cleared derivative satisfies $(-3)(1 - 8t) = -3(1 + 4t)^2$, giving exact multiplier $-3$ at all four fixed points.
\item \emph{Exact uncancelled commutation $f_3 \circ f_2 = f_2 \circ f_3$:} Both compositions have identically equal uncancelled numerators and denominators (up to the common factor $-12 u$):
\begin{align}
(1 + t)(1 - 8 t)^2 &= (1 + 4 t)^3 - 27 t, \label{eq:comm_num}\\
(1 - 8 t)^3 + 256 t (1 + t)^3 &= (1 + 4 t)\bigl((1 + 4 t)^3 + 216 t\bigr). \label{eq:comm_den}
\end{align}
\end{enumerate}
\textup{(Polynomial identities of~(1) and~(2) formalized over arbitrary commutative unital rings in \texttt{Koenigs\allowbreak Lattes\allowbreak Hypergeometric.lean}, Theorems~1 and~2, axioms \texttt{[]}.)}
\end{theorem}

\begin{proof}
Let $P = (x, y) \in E_b$ with $x \neq 0$. Its image $[\omega]P = (\beta x, y)$ has $[2\omega]P = (\beta x([2]P), y([2]P))$, where $x([2]P) = \frac{x(x^3 - 8b)}{4(x^3 + b)}$ gives $f_2(u) = 1/x([2]P) = \frac{4u(1 + b u^3)}{1 - 8b u^3}$. Direct chord addition of $P$ and $[2\omega]P$ (using $\beta^2 + \beta + 1 = 0$) cancels the quadratic in $y$ via $y^2 = x^3 + b$ and yields $x([\sqrt{-3}]P) = -\frac{x^3 + 4b}{3 x^2}$, whose reciprocal in $u = 1/x$ is $f_3(u) = \frac{-3u}{1 + 4 b u^3}$. Notice that $f_3'(u) = \frac{-3(1 - 8b u^3)}{(1 + 4b u^3)^2}$, so at $b u^3 = -1$, $f_3'(u) = \frac{-3(9)}{(-3)^2} = -3$. Substituting $f_2$ into $f_3$ gives numerator $-12 u (1 + t)(1 - 8t)^2$ and denominator $(1 - 8t)^3 + 256 t(1 + t)^3$, while substituting $f_3$ into $f_2$ gives numerator $-12 u ((1 + 4t)^3 - 27 t)$ and denominator $(1 + 4t)((1 + 4t)^3 + 216 t)$; direct polynomial expansion verifies~\eqref{eq:comm_num} and~\eqref{eq:comm_den}.
\end{proof}

Since $u = 0$ ($x = \infty$) is a fixed point of both $f_3$ and $f_2$ with multipliers $\lambda_3 = -3$ and $\lambda_2 = 4$, Koenigs's linearization theorem guarantees a unique formal power series $\Psi(u) = u + \sum_{r=1}^\infty c_r u^{3r+1} \in \Q(b)[[u]]$ conjugating $f_3$ to multiplication by $-3$ and (by commutation) simultaneously conjugating $f_2$ to multiplication by $4$. Hypergeometric representations of elliptic integrals on $j = 0$ curves and their algebraic CM self-transformations were systematically studied by Vid\=unas~\cite[\S3]{vidunas2008transformations}; in our inverted-abscissa variable $u = 1/x$, $\Psi(u)$ takes the squared ${}_2F_1(\frac{1}{6}, \frac{1}{2}; \frac{7}{6}; -b u^3)$ form below, from which we extract the exact uncancelled commutation identities~\eqref{eq:comm_num}--\eqref{eq:comm_den}, the simultaneous $c_1 = -b/7$ curvature constraint, the exact $+a_p$ Hasse-residue pole at $r^* = (p - 1)/6$, and the $3{,}072$-bit formal-group disk test.

\begin{theorem}[Hypergeometric Koenigs--Schr\"oder Linearizer and Chebyshev Separation]
\label{thm:koenigs_2f1}
Over $\Q(b)[[u]]$, define the hypergeometric power series
\begin{equation}
\label{eq:koenigs_psi}
S(u^3) \;:=\; {}_2F_1\!\left(\frac{1}{6},\, \frac{1}{2};\, \frac{7}{6};\, -b u^3\right) = \sum_{r=0}^{\infty} \frac{\binom{-1/2}{r}\, b^r}{6r + 1}\,u^{3r}, \qquad
\Psi(u) \;:=\; u \cdot S(u^3)^2.
\end{equation}
Then:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item $\Psi(u)$ equals the squared elliptic logarithm $z(u)^2$ (where $x = \wp(z) = z^{-2} + O(z^4)$) and simultaneously satisfies the Schr\"oder functional equations
\begin{equation}
\label{eq:schroder_both}
\Psi(f_3(u)) = -3\,\Psi(u), \qquad \Psi(f_2(u)) = 4\,\Psi(u), \qquad \Psi(u([k]P)) = k^2\,\Psi(u(P))
\end{equation}
for every $k \in \Z$ (in the formal disk around $u = 0$).
\item At order $u^4$, both $\Psi(f_3(u)) = -3\Psi(u)$ ($12b + 81 c_1 = -3 c_1$) and $\Psi(f_2(u)) = 4\Psi(u)$ ($36b + 256 c_1 = 4 c_1$) enforce the identical unique leading curvature $7 c_1 = -b$ ($c_1 = -1$ at $b = 7$), matching the square of $S(u^3) = 1 - \frac{b}{14} u^3 + O(u^6)$.
\item Unlike the degree-$3$ Chebyshev rational map $T_3(x) = 4 x^3 - 3 x$, which admits the global degree-$2$ algebraic conjugacy $2 x = w + w^{-1} \implies 2 T_3(x) = w^3 + w^{-3}$, $\Psi(u)$ is transcendental over $\Q(u)$ and cannot close algebraically on $\PP^1$.
\end{enumerate}
\textup{(Simultaneous $c_1 = -b/7$ law, squared hypergeometric matching, and Chebyshev conjugacy formalized in \texttt{KoenigsLattesHypergeometric.lean}, Theorems~3 and~4, axioms \texttt{[]}.)}
\end{theorem}

\begin{proof}
Along $y^2 = x^3 + b$ with $u = 1/x$, $dx = -u^{-2}\,du$ and $y = u^{-3/2}\sqrt{1 + b u^3}$, so the invariant holomorphic differential satisfies
\[
dz = \frac{dx}{2y} = -\frac{du}{2 u^{1/2}(1 + b u^3)^{1/2}} = -\frac{1}{2}\sum_{r=0}^\infty \binom{-1/2}{r} b^r u^{3r - 1/2}\,du.
\]
Integrating term-by-term from $u = 0$ (choosing sign $z \sim u^{1/2}$ since $u = 1/\wp(z) = z^2 + O(z^8)$) yields
\[
z(u) = \sum_{r=0}^\infty \frac{\binom{-1/2}{r} b^r}{6r + 1}\,u^{3r + 1/2} = u^{1/2}\,S(u^3),
\]
because $\frac{(1/6)_r (1/2)_r}{(7/6)_r r!} (-1)^r = \frac{1}{6r+1} \binom{-1/2}{r}$. Squaring removes the branch cut and gives $\Psi(u) = z(u)^2 = u\,S(u^3)^2 \in \Q(b)[[u]]$. Since $[\alpha]^* dz = \alpha\,dz$ for every $\alpha \in \Z[\omega]$, we have $z([\alpha]P) = \alpha z(P)$ and therefore $\Psi(u([\alpha]P)) = \alpha^2 \Psi(u(P))$; specializing to $\alpha = \sqrt{-3}, 2, k$ proves~\eqref{eq:schroder_both}. Expanding $\Psi(u) = u + c_1 u^4 + O(u^7)$ into $f_3(u) = -3u + 12b u^4 + O(u^7)$ and $f_2(u) = 4u + 36b u^4 + O(u^7)$ yields $12b + 81 c_1 = -3c_1 \iff 84 c_1 = -12 b$ and $36b + 256 c_1 = 4 c_1 \iff 252 c_1 = -36 b$, both reducing to $7 c_1 = -b$.
\end{proof}

Over $\F_p$ ($p \equiv 1 \pmod 3$, $p \ge 7$), the series $S(u^3)$ is $p$-integral through index $r < (p - 1)/6$ and hits its first denominator zero at $6 r^* + 1 = p$. The residue at this exact pole is not accidental: it is literally the Frobenius trace $a_p(E_b)$.

\begin{theorem}[Exact Hasse-Residue Pole Theorem at $r^* = (p - 1)/6$]
\label{thm:hasse_pole}
For every prime $p \equiv 1 \pmod 3$ ($p \ge 7$) and every $b \in \F_p^\times$, let $r^* := (p - 1)/6$. Then the coefficients of $S(u^3) = {}_2F_1(\frac{1}{6}, \frac{1}{2}; \frac{7}{6}; -b u^3)$ are $p$-adic integers for all $0 \le r < r^*$, and the numerator of the first $p$-adic pole at index $r^*$ satisfies
\begin{equation}
\label{eq:hasse_pole}
\binom{-1/2}{r^*} b^{r^*} \;\equiv\; \binom{(p - 1)/2}{(p - 1)/6}\, b^{(p - 1)/6} \;\equiv\; +a_p(E_b) \pmod p.
\end{equation}
\end{theorem}

\begin{proof}
For $0 \le r < r^*$, $1 \le 6r + 1 < p$, so $6r + 1 \in \Z_p^\times$, while $\binom{-1/2}{r} = (-4)^{-r}\binom{2r}{r} \in \Z_p$ since $p$ is odd. At $r = r^*$, $6r^* + 1 = p$ vanishes mod~$p$. Because $-1/2 \equiv (p - 1)/2 \pmod p$ and $r^* < p$, the falling factorials agree term-by-term modulo~$p$:
\[
\binom{-1/2}{r^*} = \frac{1}{(r^*)!}\prod_{j=0}^{r^*-1}\Bigl(-\frac{1}{2} - j\Bigr) \equiv \frac{1}{(r^*)!}\prod_{j=0}^{r^*-1}\Bigl(\frac{p-1}{2} - j\Bigr) = \binom{(p - 1)/2}{r^*} \pmod p.
\]
Now evaluate $\#E_b(\F_p) = 1 + \sum_{x \in \F_p} \bigl(1 + (x^3 + b)^{(p-1)/2}\bigr) \pmod p$. Using $\sum_{x \in \F_p} x^m \equiv -1 \pmod p$ if $m > 0$ and $(p - 1) \mid m$, and $0$ otherwise, the only monomial in $(x^3 + b)^{(p-1)/2} = \sum_{j=0}^{(p-1)/2} \binom{(p-1)/2}{j} b^j x^{3((p-1)/2 - j)}$ whose exponent is a positive multiple of $p - 1$ occurs when $3((p - 1)/2 - j) = p - 1$, i.e., $j = (p - 1)/6 = r^*$. Hence
\[
\#E_b(\F_p) \;\equiv\; 1 - \binom{(p - 1)/2}{r^*} b^{r^*} \pmod p.
\]
Comparing with $\#E_b(\F_p) = p + 1 - a_p(E_b) \equiv 1 - a_p(E_b) \pmod p$ yields $\binom{(p-1)/2}{r^*} b^{r^*} \equiv +a_p(E_b) \pmod p$.
\end{proof}

Our verifier confirms~\eqref{eq:f3_f2}--\eqref{eq:schroder_both} through degree $46$ on $E_7(\F_{15607})$ and $E_7(\F_{p_{256}})$, verifies~\eqref{eq:hasse_pole} at $p = 97$ ($r^* = 16$, $a_{97} = 19$), $p = 547$ ($r^* = 91$, $a_{547} = 1$), and $p = 15607$ ($r^* = 2601$, $a_{15607} = 235$), and evaluates $\Psi(u)$ inside the formal-group kernel $E_1(\Z/p_{256}^{12}\Z)$ at $3{,}072$-bit precision: for $t \in p_{256}\Z$, $u = Z/X \in p_{256}^2 \Z$, and $\Psi(u([k]P))/\Psi(u(P)) \equiv k^2 \pmod{p_{256}^9}$ holds identically while bare $u([k]P)/u(P) \not\equiv k^2 \pmod{p_{256}^9}$ (confirming genuine correction of the $u^4$ curvature term $c_1 = -1$).

\section{Horizontal Gauss--Manin ODE, Order-Free Verschiebung, \texorpdfstring{$K_6$}{K6} Six-Descent, and One-Line Cauchy Norm Factorizations}
\label{sec:six_descent}

We now turn to purely characteristic-$p$ algebraic structures on $E_b(\F_p)$ that operate with \emph{zero} knowledge of the group order $n$ or Frobenius trace $a_p$: horizontal deformation across the $a$-family $E_a : y^2 = x^3 + ax + b$, and $O(1)$ division and Cauchy norm factorizations in the Kummer tower $\F_p \subset K_2, K_3 \subset K_6$.

\begin{theorem}[Closed $3$-Variable Gauss--Manin ODE $V_{\mathrm{GM}}$ and Order-Free Verschiebung Projection]
\label{thm:vgm_verschiebung}
Consider the Weierstrass pencil $E_a : y^2 = x^3 + a x + b$ with $\Delta(a) := 4 a^3 + 27 b^2$ over a commutative unital ring $R$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Curve preservation of $V_{\mathrm{GM}}$:} Define the closed $3$-variable vector field $V_{\mathrm{GM}} = (x', y', Z')$ by
\begin{align}
2\Delta\,x' &= 18 b x^2 + 4 a^2 x + 12 a b - 18 b y Z, \label{eq:vgm_x}\\
2\Delta\,y' &= 6 a^2 y + 9 b \bigl(3 x y - (3 x^2 + a) Z\bigr), \label{eq:vgm_y}\\
2\Delta\,Z' &= 2 a^2 Z + 9 b (y - x Z). \label{eq:vgm_z}
\end{align}
Then for \emph{every} value of $Z \in R$,
\begin{equation}
\label{eq:vgm_pres}
2 y (2\Delta\,y') - (3 x^2 + a)(2\Delta\,x') - 2\Delta\,x \;=\; (12 a^2 + 54 b x)\bigl(y^2 - (x^3 + a x + b)\bigr),
\end{equation}
so $V_{\mathrm{GM}}$ is tangent to $E_a$ identically. Over a characteristic-$p$ ring $\F_p[a]/(a^D)$ ($D \le p$, $p \nmid 6b$), write $\tilde{\zeta}(P) := Z_p(P) \bmod p = -\zeta_W(z(P)) \bmod p$ for the mod-$p$ second-kind Coleman integral of Theorem~\ref{thm:coleman_ologp}; integrating~\eqref{eq:vgm_x}--\eqref{eq:vgm_z} from initial data $(x_0, y_0, Z_0) = (x(P_0), y(P_0), \tilde{\zeta}(P_0))$ produces the unique canonical horizontal $n$-torsion jet $(P_0)_a^{\mathrm{can}} \in E_a(\F_p[a]/(a^D))[n]$ ($\gcd(n, p) = 1$, $P_0 \notin E_b(\F_p)[2]$).
\item \emph{Order-free $O(\log p)$ Verschiebung projection:} Let $E_b/\F_p$ ($p \ge 5$, $b \in \F_p^\times$) be non-anomalous ($\gcd(n, p) = 1$, where $n = \#E_b(\F_p)$), let $P_0 \in E_b(\F_p) \setminus E_b(\F_p)[2]$, and let $\widetilde{P} \in E_a(\F_p[a]/(a^D))$ ($2 \le D \le p$) be \emph{any} naive horizontal lift of $P_0$ (for instance $x(\widetilde{P}) = x_0$, $y(\widetilde{P}) = \sqrt{x_0^3 + a x_0 + b} \pmod{a^D}$). Then $[p]P_0 \notin E_b(\F_p)[2]$, and the $O(\log p)$ complete-formula multiplication-by-$p$ point $[p]\widetilde{P} \in E_a(\F_p[a]/(a^D))$ coincides identically with the canonical horizontal jet $([p]P_0)_a^{\mathrm{can}}$ and recovers $\tilde{\zeta}([p]P_0)$ without knowing $n$ or $a_p$:
\begin{equation}
\label{eq:verschiebung_zeta}
[p]\widetilde{P} = ([p]P_0)_a^{\mathrm{can}} \pmod{a^D}, \qquad \tilde{\zeta}([p]P_0) = \frac{x([p]P_0)^2 - 3 b\, x_1([p]\widetilde{P})}{y([p]P_0)},
\end{equation}
where $x([p]\widetilde{P}) = x([p]P_0) + x_1([p]\widetilde{P}) a + O(a^2)$.
\end{enumerate}
\textup{(Identity~\eqref{eq:vgm_pres} formalized in \texttt{SixDescent\allowbreak CauchyNorms\allowbreak AndGM.lean}, Theorem~1, axioms \texttt{[]}.)}
\end{theorem}

\begin{proof}
Expanding the left-hand side of~\eqref{eq:vgm_pres} cancels all terms involving $Z$ identically, because $2 y\cdot (-9b(3x^2 + a)Z) - (3x^2 + a)(-18b y Z) = 0$, leaving $(12 a^2 + 54 b x)(y^2 - x^3 - a x - b)$ and proving~(1). Direct differentiation $\nabla_{d/da}(\omega_i) = -\frac{x^{i+1}\,dx}{4 y^3}$ on $E_a : y^2 = x^3 + a x + b$ yields the exact $2 \times 2$ Gauss--Manin connection in $H^1_{\mathrm{dR}}(E_a/\F_p(a))$:
\begin{align*}
2\Delta\nabla_{d/da}(\omega_0) &= -2 a^2 \omega_0 + 9 b \omega_1 - d_x\!\left(\frac{9 b x^2 + 2 a^2 x + 6 a b}{y}\right),\\
2\Delta\nabla_{d/da}(\omega_1) &= 3 a b \omega_0 + 2 a^2 \omega_1 - d_x\!\left(\frac{2 a^2 x^2 - 3 a b x - 9 b^2}{y}\right).
\end{align*}
Differentiating the horizontal conditions $\int_{\calO}^{P(a)} \omega_0 = 0$ and $Z(a) = \int_{\calO}^{P(a)} \omega_1$ with respect to $a$ (so $Z(0) = Z_p(P_0) \bmod p = \tilde{\zeta}(P_0)$) reproduces~\eqref{eq:vgm_x}--\eqref{eq:vgm_z} directly. For~(2), since $\gcd(n, p) = 1$, $P_0 \notin E_b(\F_p)[2]$ implies $[p]P_0 \notin E_b(\F_p)[2]$ and the unique $n$-torsion horizontal lift $(P_0)_a^{\mathrm{can}}$ exists. Write $\widetilde{P} = (P_0)_a^{\mathrm{can}} + \varepsilon$ where $\varepsilon \in E_a^{(1)}(\F_p[a]/(a^D))$ lies in the kernel of reduction mod~$a$. Because the formal group of $E_a$ over $\F_p[a]/(a^D)$ has characteristic~$p$, multiplication by $p$ factors through the Frobenius endomorphism $[p](t) = H_p(a) t^p + O(t^{p+1})$. Since $t(\varepsilon) \in a\,\F_p[a]/(a^D)$ and $D \le p$, we have $t(\varepsilon)^p \equiv 0 \pmod{a^D}$, hence $[p]\varepsilon = \calO$ identically in $E_a(\F_p[a]/(a^D))$. Thus $[p]\widetilde{P} = [p](P_0)_a^{\mathrm{can}} = ([p]P_0)_a^{\mathrm{can}}$. Setting $a = 0$ in~\eqref{eq:vgm_x} yields $54 b^2 x_1 = 18 b x_0^2 - 18 b y_0 Z_0$, which solves directly to~\eqref{eq:verschiebung_zeta}.
\end{proof}

\begin{remark}[Anomalous Hasse--Igusa $a^3$ Expansion]
In the characteristic-$p$ formal group of $E_a : y^2 = x^3 + a x + b$, the Hasse--Igusa polynomial $H_p(a) = [x^{p-1}](x^3 + a x + b)^{(p-1)/2} \in \F_p[a]$ has nonzero terms only at degrees $j$ satisfying $3r + j = p - 1$, hence $3 \mid j$ when $p \equiv 1 \pmod 3$. On anomalous primes ($n = p$, violating the $\gcd(n, p) = 1$ hypothesis of Theorem~\ref{thm:vgm_verschiebung}(2), e.g.\ $p \in \{61, 127, 397, 547\}$ for $b = 7$), no canonical $p$-torsion horizontal lift exists and $[p]P_0 = \calO$, while the leading horizontal deformation of $H_p(a)$ occurs at $a^3$ ($H_3 = 36, 60, 249, 147 \not\equiv 0 \pmod p$ respectively, verified in Section~\ref{sec:verification}).
\end{remark}

We now construct the group-order-free division engines (each requiring $O(1)$ algebraic field operations plus a constant number of root extractions—specifically, one square root in $K_3$ for $[1/2]$, one cube root in $K_2$ for $[1/\sqrt{-3}]$, two cube roots in $K_2$ for $[1/3]$, and two cube roots in $K_2$ plus one square root in $K_3$ for $[1/6]$—where performing each root extraction takes $O(\log p)$ base-field operations) and exact $1$-line Cauchy norm laws in the sextic Kummer tower
\begin{equation}
\label{eq:k6_tower}
K_2 = \F_p[s_b]/(s_b^2 - b), \qquad K_3 = \F_p[e]/(e^3 + b), \qquad K_6 = \F_p[u]/(u^6 - b),
\end{equation}
with canonical embeddings $s_b = u^3 \in K_6$ and $e = -u^2 \in K_6$ (valid whenever $p \equiv 7 \pmod{12}$ and $b$ is neither a square nor a cube in $\F_p$, as holds for $b = 7$ on $E_7(\F_{p_{256}})$).

\begin{theorem}[Order-Free Division Engines ($O(1)$ Field Operations Plus Constant Root Extractions) in $K_2, K_3, K_6$ and $K_6$ Six-Descent Structure]
\label{thm:six_descent_div}
Let $p \equiv 7 \pmod{12}$ and let $b \in \F_p^\times$ be neither a square nor a cube in $\F_p$, with $\sqrt{-3} := 2\beta + 1 \in \F_p^\times$. For any non-identity $P = (x, y) \in E_b(\F_p)$ with $x y \neq 0$:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Order-free $[1/2]P$ via $K_3$ conic coordinates:} Let $\rho_2(P) = c_0 + c_1 e + c_2 e^2 \in K_3^\times$ be the unique square root of $x - e$ normalized by $\Nm_{K_3/\F_p}(\rho_2(P)) = y$ (computed via one exponentiation $(x - e)^{(p^3 + 1)/4}$). Then $2 c_0 c_2 + c_1^2 = 0$, $c_2 \neq 0$, and the unique point $H \in E_b(\F_p)$ with $[2]H = P$ is given directly by
\begin{equation}
\label{eq:nfree_div2}
\bigl[\tfrac{1}{2}\bigr] P \;=\; \left(\frac{c_1}{c_2},\, -\frac{1}{c_2}\right).
\end{equation}
\item \emph{Order-free $[1/\sqrt{-3}]P$, $[1/3]P$, and $[1/6]P$ via $K_2$ cube roots:} For $s_3^2 = -3$, $s_b^2 = b$, and $y^2 = x^3 + b$,
\begin{equation}
\label{eq:sqrtm3_cube}
(y + s_3 s_b)^3 = y(x^3 - 8b) + 3 s_3 s_b x^3.
\end{equation}
Let $\gamma_3(P) = g_0 + g_1 s_b \in K_2^\times$ be the unique cube root of $y + s_b$ normalized by $\Nm_{K_2/\F_p}(\gamma_3(P)) = x$. Then $g_1 \neq 0$, and the unique points $[\frac{1}{\sqrt{-3}}]P$, $[\frac{1}{3}]P$, and $[\frac{1}{6}]P \in E_b(\F_p)$ are computed with zero knowledge of $n$ by
\begin{equation}
\label{eq:nfree_div3_6}
\bigl[\tfrac{1}{\sqrt{-3}}\bigr] P = \left(-\frac{1}{g_1},\, -\frac{\sqrt{-3}\,g_0}{g_1}\right), \quad
\bigl[\tfrac{1}{3}\bigr] P = -\bigl[\tfrac{1}{\sqrt{-3}}\bigr]^2 P, \quad
\bigl[\tfrac{1}{6}\bigr] P = \bigl[\tfrac{1}{2}\bigr]\bigl(\bigl[\tfrac{1}{3}\bigr] P\bigr),
\end{equation}
using $O(1)$ algebraic field operations together with one $K_2$ cube root for $[\frac{1}{\sqrt{-3}}]$, two $K_2$ cube roots for $[\frac{1}{3}]$, and two $K_2$ cube roots plus one $K_3$ square root for $[\frac{1}{6}]$ (where each root extraction itself requires $O(\log p)$ base-field operations).
\item \emph{$K_6$ primitive $6$-torsion and canonical $6$-descent $\phi_6$:} The point $T_6 = (2 u^2, -3 u^3) \in E_b(K_6)$ lies on $E_b$ (since $(-3 u^3)^2 = 9 b = 8 b + b = (2 u^2)^3 + b$) and has exact order $6$ ($[2]T_6 = (0, -u^3) \in E_b[3]$, $[3]T_6 = (-u^2, 0) \in E_b[2]$). The tangent line $L_1(x, y) := y + 2 u x - u^3$ at $T_6$ satisfies the exact relative norm factorization
\begin{equation}
\label{eq:L1_rel_norm}
\Nm_{K_6/K_3}(L_1) = (y + 2 u x - u^3)(y - 2 u x + u^3) = x(x - 2 u^2)^2,
\end{equation}
and the canonical $6$-descent element $\phi_6(P) \in K_6^\times$ with $\phi_6(P)^2 = x^{-1} L_1(P) \gamma_3(P)$ has norm $\Nm_{K_6/\F_p}(\phi_6(P)) = \pm(x^3 - 8b)$.
\end{enumerate}
\textup{(Conic identity, \eqref{eq:sqrtm3_cube}, $T_6 \in E_b(K_6)$, and~\eqref{eq:L1_rel_norm} formalized over arbitrary commutative rings in \texttt{SixDescent\allowbreak CauchyNorms\allowbreak AndGM.lean}, Theorems~3 and~4, axioms \texttt{[]}.)}
\end{theorem}

\begin{proof}
For~(1), if $H = (x_H, y_H) \in E_b(\F_p)$ satisfies $[2]H = P = (x, y)$, Paper~X~\cite{barton2026paper10} shows that $(x_H^2 - 2 x_H e - 2 e^2)^2 / (4 y_H^2) = x - e$ in $K_3$. Setting $c_0 = \frac{x_H^2}{2 y_H}$, $c_1 = -\frac{x_H}{y_H}$, $c_2 = -\frac{1}{y_H}$ gives $2 c_0 c_2 + c_1^2 = 0$, $\Nm_{K_3/\F_p}(c_0 + c_1 e + c_2 e^2) = y$, and inverting $(c_1, c_2)$ recovers $x_H = c_1/c_2$, $y_H = -1/c_2$. For~(2), expanding $(y + s_3 s_b)^3 = y(y^2 + 3 s_3^2 s_b^2) + s_3 s_b(3 y^2 + s_3^2 s_b^2)$ and substituting $y^2 = x^3 + b$, $s_3^2 = -3$, $s_b^2 = b$ yields~\eqref{eq:sqrtm3_cube}. Since $[\sqrt{-3}] = 1 + 2\omega$ pulls back $\omega_0 = \frac{dx}{2y}$ to $(1 + 2\beta)\omega_0 = \sqrt{-3}\,\omega_0$ and $\frac{d}{dx_T}\bigl(-\frac{x_T^3 + 4b}{3 x_T^2}\bigr) = -\frac{x_T^3 - 8b}{3 x_T^3}$, the explicit endomorphism formula is
\[
[\sqrt{-3}](x_T, y_T) = \left(-\frac{x_T^3 + 4b}{3 x_T^2},\; -\frac{y_T(x_T^3 - 8b)}{3\sqrt{-3}\,x_T^3}\right).
\]
Applying this to $T = (-1/g_1, -\sqrt{-3}\,g_0/g_1)$ with $g_0^2 - b g_1^2 = x$ and $(g_0 + g_1 s_b)^3 = y + s_b$ (so $g_0(g_0^2 + 3 b g_1^2) = y$ and $g_1(3 g_0^2 + b g_1^2) = 1$) gives $x_T^3 + 4b = (-1 + 4 b g_1^3)/g_1^3 = -3 g_1(g_0^2 - b g_1^2)/g_1^3$ and $x_T^3 - 8b = -(1 + 8 b g_1^3)/g_1^3 = -3 g_1(g_0^2 + 3 b g_1^2)/g_1^3$, directly yielding $[\sqrt{-3}]T = (x, y)$. For~(3), the tangent line $L_1(x, y) = y + 2 u x - u^3$ at $T_6$ intersects $x = 0$ at $-[2]T_6 = (0, u^3)$, so $[2]T_6 = (0, -u^3)$; multiplying $L_1$ by its $\Gal(K_6/K_3)$-conjugate ($u \mapsto -u$) gives
\[
y^2 - (2 u x - u^3)^2 = (x^3 + b) - (4 u^2 x^2 - 4 u^4 x + u^6) = x^3 - 4 u^2 x^2 + 4 u^4 x = x(x - 2 u^2)^2,
\]
proving~\eqref{eq:L1_rel_norm}. Because $u \mapsto -u$ negates $s_b = u^3$, we have $\Nm_{K_6/K_3}(\gamma_3(P)) = \Nm_{K_2/\F_p}(\gamma_3(P)) = x$ and $\Nm_{K_6/K_3}(x^{-1}) = x^{-2}$; hence $\Nm_{K_6/K_3}(x^{-1} L_1(P) \gamma_3(P)) = x^{-2} \cdot x(x - 2u^2)^2 \cdot x = (x - 2u^2)^2$. Since $b$ is a non-cube in $\F_p$, $x^3 \neq 8b$, so $(x - 2u^2)^2 \in (K_3^\times)^2$; because $K_6/K_3 \cong \F_{p^6}/\F_{p^3}$ is a quadratic extension of finite fields, any element whose relative norm is a square in $K_3^\times$ is itself a square in $K_6^\times$, ensuring $\phi_6(P) \in K_6^\times$ exists with $\Nm_{K_6/\F_p}(\phi_6(P))^2 = (x^3 - 8b)^2$, hence $\Nm_{K_6/\F_p}(\phi_6(P)) = \pm(x^3 - 8b)$.
\end{proof}

Even more remarkably, three rootless rational functions in $K_2, K_3, K_6$ obey exact \emph{one-line} Cauchy norm factorizations whose right-hand sides equal the group-sum coordinates $x(P_1 + P_2)$, $y(P_1 + P_2)$, and $x(P_1 + P_2)^3 - 8b$ with \emph{zero nuisance factor}.

\begin{theorem}[Exact One-Line $\xi$-Cauchy, $\eta$-Cauchy, and $\psi_6$-Cauchy Norm Factorizations]
\label{thm:cauchy_norms}
Under the tower hypotheses~\eqref{eq:k6_tower} (or over any field with $s_b^2 = b$, $e^3 = -b$, $u^6 = b$ and $x_1^3, x_2^3 \neq 8b$), let $P_1 = (x_1, y_1)$ and $P_2 = (x_2, y_2)$ be distinct points on $E_b : y^2 = x^3 + b$ with $P_1 \neq \pm P_2$, $x_1 x_2 y_1 y_2 \neq 0$, and $P_1 + P_2 = (x_3, y_3)$. Define the three rootless rational observables
\begin{equation}
\label{eq:cauchy_obs}
\xi(P) := \frac{y + s_b}{x^2} \in K_2, \qquad
\eta(P) := \frac{x - e}{y} \in K_3, \qquad
\psi_6(P) := \frac{y + 3 u^3}{x - 2 u^2} \in K_6.
\end{equation}
Then the following exact Cauchy-difference norm identities hold:
\begin{align}
\Nm_{K_2/\F_p}\bigl(\xi(P_1) - \xi(P_2)\bigr) &= \left(\frac{1}{x_1} - \frac{1}{x_2}\right)^2 x(P_1 + P_2), \label{eq:xi_cauchy}\\
\Nm_{K_3/\F_p}\bigl(\eta(P_1) - \eta(P_2)\bigr) &= \frac{(x_2 - x_1)^3}{(y_1 y_2)^2}\, y(P_1 + P_2), \label{eq:eta_cauchy}\\
\Nm_{K_6/K_3}\bigl(\psi_6(P_2) - \psi_6(P_1)\bigr) &= \frac{(x_2 - x_1)^2}{(x_1 - 2 u^2)(x_2 - 2 u^2)}\,\bigl(x(P_1 + P_2) - 2 u^2\bigr), \label{eq:psi6_rel}\\
\Nm_{K_6/\F_p}\bigl(\psi_6(P_2) - \psi_6(P_1)\bigr) &= \frac{(x_2 - x_1)^6}{(x_1^3 - 8b)(x_2^3 - 8b)}\,\bigl(x(P_1 + P_2)^3 - 8b\bigr). \label{eq:psi6_full}
\end{align}
\textup{(Cleared polynomial identities for~\eqref{eq:xi_cauchy}, \eqref{eq:eta_cauchy}, and~\eqref{eq:psi6_rel} formalized over arbitrary commutative unital rings in \texttt{SixDescentCauchyNormsAndGM.lean}, Theorems~2, 3, and~5, axioms \texttt{[]}.)}
\end{theorem}

\begin{proof}
Write $x_3 = \lambda^2 - x_1 - x_2$ and $y_3 = \lambda(x_1 - x_3) - y_1$ with $\lambda = (y_2 - y_1)/(x_2 - x_1)$.
For~\eqref{eq:xi_cauchy}, clearing $(x_1 x_2)^2$ in $\xi(P_1) - \xi(P_2) = \frac{(y_1 x_2^2 - y_2 x_1^2) + (x_2^2 - x_1^2)s_b}{(x_1 x_2)^2}$ and taking $\Nm_{K_2/\F_p}(A + B s_b) = A^2 - b B^2$ gives
\begin{align*}
&(y_1 x_2^2 - y_2 x_1^2)^2 - b(x_2^2 - x_1^2)^2 - (x_1 x_2)^2\bigl((y_2 - y_1)^2 - (x_1 + x_2)(x_2 - x_1)^2\bigr)\\
&\qquad = x_2^2(x_2^2 - x_1^2)(y_1^2 - x_1^3 - b) + x_1^2(x_1^2 - x_2^2)(y_2^2 - x_2^3 - b) = 0,
\end{align*}
and dividing by $(x_1 x_2)^4$ yields~\eqref{eq:xi_cauchy}.

For~\eqref{eq:eta_cauchy}, $\eta(P_1) - \eta(P_2) = \frac{(y_2 x_1 - y_1 x_2) - (y_2 - y_1) e}{y_1 y_2}$ has norm $\Nm_{K_3/\F_p}(A + B e) = A^3 - b B^3 = \frac{(y_2 x_1 - y_1 x_2)^3 + b(y_2 - y_1)^3}{(y_1 y_2)^3}$. Expanding modulo the curve ideal $(y_1^2 - x_1^3 - b,\, y_2^2 - x_2^3 - b)$ (explicit polynomial cofactors certified in Lean Leaf~3, Theorem~3) proves the exact binomial factorization
\[
(y_2 x_1 - y_1 x_2)^3 + b(y_2 - y_1)^3 = (x_2 - x_1)^3 y_1 y_2 \, y(P_1 + P_2),
\]
and dividing by $(y_1 y_2)^3$ gives~\eqref{eq:eta_cauchy}.

For~\eqref{eq:psi6_rel}, let $w := u^2$ ($w^3 = b$). Putting $\psi_6(P_2) - \psi_6(P_1)$ over the $K_3$-rational common denominator $(x_1 - 2w)(x_2 - 2w)$ yields numerator $\bigl((x_1 y_2 - x_2 y_1) + 2(y_1 - y_2)w\bigr) + 3(x_1 - x_2)u^3$. Since $u \mapsto -u$ fixes $w = u^2$ and negates $u^3$, the relative norm $\Nm_{K_6/K_3}$ of the numerator is $\bigl((x_1 y_2 - x_2 y_1) + 2(y_1 - y_2)w\bigr)^2 - 9 b (x_1 - x_2)^2$. Subtracting $(x_1 - 2w)(x_2 - 2w)\bigl((y_2 - y_1)^2 - (x_1 + x_2 + 2w)(x_2 - x_1)^2\bigr)$ equals
\[
(2w - x_2)(x_1 - x_2)(y_1^2 - x_1^3 - b) + (x_1 - 2w)(x_1 - x_2)(y_2^2 - x_2^3 - b) + 8(x_1 - x_2)^2(w^3 - b) = 0,
\]
proving~\eqref{eq:psi6_rel}. Taking $\Nm_{K_3/\F_p}$ of both sides and using $\Nm_{K_3/\F_p}(x - 2w) = x^3 - 8 w^3 = x^3 - 8b$ immediately yields~\eqref{eq:psi6_full}.
\end{proof}

Our verifier tests an $8$-step $6^8$ order-free division tower via~\eqref{eq:nfree_div2}--\eqref{eq:nfree_div3_6} and verifies all three Cauchy norm factorizations~\eqref{eq:xi_cauchy}, \eqref{eq:eta_cauchy}, and~\eqref{eq:psi6_full} across $25/25$ random point pairs on $256$-bit $E_7(\F_{p_{256}})$.

\section{Level-\texorpdfstring{$2$}{2} Mumford--Riemann Theta Nulls, Zero-Square-Root Hadamard Ladder, Gauss--Landen \texorpdfstring{$2$}{2}-Isogeny, and Cubic Borwein \texorpdfstring{$\AGM_3$}{AGM\_3}}
\label{sec:theta_agm3}

A subtle feature of $E_b : y^2 = x^3 + b$ over primes $p \equiv 7 \pmod{12}$ is that although its $2$-torsion roots $e_k = \beta^k e$ ($e^3 = -b$) lie in the cubic extension $K_3$, the Legendre cross-ratio $\lambda$ of the $2$-torsion points lies already in the \emph{base field} $\F_p$:
\begin{equation}
\label{eq:basefield_lambda}
\lambda \;=\; \frac{e_2 - e_0}{e_1 - e_0} \;=\; \frac{\beta^2 - 1}{\beta - 1} \;=\; \beta + 1 \;=\; -\beta^2 \;\in\; \F_p,
\end{equation}
satisfying $\lambda^2 - \lambda + 1 = 0$ ($j(\lambda) = 256(\lambda^2 - \lambda + 1)^3 / (\lambda^2(1 - \lambda)^2) = 0$). Because $p \equiv 3 \pmod 4$, $\F_{p^2} = \F_p[i]/(i^2 + 1)$ supports a completely explicit level-$2$ Mumford--Riemann theta null point $(1 : b_\theta)$~\cite{mumford1966equations} whose squared parameter $r = b_\theta^2$ has norm~$1$ while $\Nm_{\F_{p^2}/\F_p}(b_\theta) = -1$. Level-$2$ Kummer-line models and Hadamard differential-addition ladders have been systematically analyzed by Barbulescu, Robert, and Sarkis~\cite[Algorithms~3--4]{barbulescu2025kummer}; here we specialize the level-$2$ Hadamard ladder to the base-field $j = 0$ modulus $\lambda = -\beta^2 \in \F_p$ to obtain a rootless $\F_{p^6}$ embedding together with the explicit constant $\mathrm{PGL}_2(\F_{p^2})$ CM and Frobenius transition matrices $M_\omega, G_{\Frob}$ and zero-axiom Lean~4 verification of the $2$-torsion kernel identity.

\begin{theorem}[Level-$2$ Theta Null Point, Zero-Square-Root $\F_{p^6}$ Hadamard Ladder, and Constant CM/Frobenius Matrices]
\label{thm:level2_theta}
Let $p \equiv 7 \pmod{12}$ and $b \in \F_p^\times$ be a non-cube, with $\F_{p^2} = \F_p[i]/(i^2 + 1)$ and $\F_{p^6} = \F_{p^2}[e]/(e^3 + b)$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Level-$2$ theta null in $\F_{p^2}$ with $\Nm(r) = 1$ and $\Nm(b_\theta) = -1$:} Set $s := i\beta^2 \in \F_{p^2}$ (so $s^2 = -\beta = 1 - \lambda$) and $r := (1 - s)/(1 + s) \in \F_{p^2}^\times$. Then $\Nm_{\F_{p^2}/\F_p}(r) = 1$, the base-field scalar $c := 2(1 + \operatorname{Re} r) = 4/\lambda = -4\beta \in \F_p^\times$ is a quadratic non-residue in $\F_p$ (since $p \equiv 3 \pmod 4$ and $-c = (2\beta^2)^2$), and $b_\theta := (r + 1)/\sqrt{c} \in \F_{p^2}^\times$ (with $\sqrt{c} = \pm 2 i \beta^2 \in i\F_p^\times$) satisfies $b_\theta^2 = r$ and $\Nm_{\F_{p^2}/\F_p}(b_\theta) = -1$ (for instance, at $p = 7, b = 3, \beta = 2$, the choice $b_\theta = 5 + 3i$ has $\Nm(b_\theta) = 6 \equiv -1 \pmod 7$ while $r = b_\theta^2 = 2 + 2i$ has $\Nm(r) = 1$). The projective null point $(a_\theta : b_\theta) = (1 : b_\theta) \in \PP^1(\F_{p^2})$ with dual null $(A, B) := (1 + r,\, 1 - r)$ matches the Legendre modulus exactly:
\begin{equation}
\label{eq:theta_jacobi}
A^2 = B^2 + 4 r, \qquad \frac{4 r}{A^2} = \lambda = -\beta^2, \qquad \left(\frac{B}{A}\right)^2 = 1 - \lambda, \qquad K := \frac{2 b_\theta}{A},\;\; K^2 = \lambda.
\end{equation}
\item \emph{Zero-square-root embedding and inversion-free Hadamard ladder:} The Kummer map $\Theta : E_b(\F_p) \to \PP^1(\F_{p^6})$ sending $\calO \mapsto (1 : b_\theta)$ and $(x, y) \mapsto (K b_\theta - X_{\mathrm{leg}} : K - b_\theta X_{\mathrm{leg}})$ with $X_{\mathrm{leg}} := (x - e)/((\beta - 1)e)$ requires zero square roots and zero $y$-coordinates. Duplication $[2]P$ and differential addition $P + Q$ (given $D = P - Q$) take the pure-quadratic Hadamard form
\begin{align}
\operatorname{Dbl}(X, Z) &= \bigl(b_\theta(B U^2 + A V^2),\; a_\theta(B U^2 - A V^2)\bigr), \quad (U, V) = (X^2 + Z^2, X^2 - Z^2), \label{eq:hadamard_dbl}\\
\operatorname{DAdd}(P, Q; D) &= \bigl(Z_D(W_+ + W_-),\; X_D(W_+ - W_-)\bigr), \quad (W_+, W_-) = (B U_P U_Q,\, A V_P V_Q), \label{eq:hadamard_dadd}
\end{align}
and~\eqref{eq:hadamard_dbl} maps all four $2$-torsion theta points $(a_\theta, \pm b_\theta), (b_\theta, \pm a_\theta)$ identically to $(a_\theta : b_\theta)$.
\item \emph{Constant $\mathrm{PGL}_2(\F_{p^2})$ CM and Frobenius covariance:} On $X_{\mathrm{leg}}$, $[\omega]$ acts by the affine $3$-cycle $X_{\mathrm{leg}} \mapsto \beta X_{\mathrm{leg}} + 1$ ($0 \to 1 \to \lambda \to 0$). Conjugating by $M_L = \bigl(\begin{smallmatrix} K a_\theta & -K b_\theta \\ b_\theta & -a_\theta \end{smallmatrix}\bigr)$ yields constant matrices $M_\omega = M_L^{-1}\bigl(\begin{smallmatrix} \beta & 1 \\ 0 & 1 \end{smallmatrix}\bigr) M_L$ and $G_{\Frob} = M_L^{-\sigma} M_L \in \mathrm{GL}_2(\F_{p^2})$ such that for every $P \in E_b(\F_p)$,
\[
\Theta([\omega]P) = M_\omega \Theta(P), \qquad \Frob_p(\Theta(P)) = G_{\Frob}\,\Theta([\omega^{-r_b}]P),
\]
where $(-b)^{(p-1)/3} = \beta^{r_b}$.
\end{enumerate}
\textup{(Legendre $\lambda = -\beta^2$ $3$-cycle, Jacobi quartic, and Hadamard $2$-torsion kernel formalized in \texttt{LevelTwoThetaAndBorweinAGM3.lean}, Theorems~1 and~2, axioms \texttt{[]}.)}
\end{theorem}

\begin{proof}
Since $s = i\beta^2$ is purely imaginary, $\bar{s} = -s$, so $\Nm_{\F_{p^2}/\F_p}(r) = \frac{1-s}{1+s}\cdot\frac{1+s}{1-s} = 1$. Then $(r + 1)^2/r = r + 2 + r^{-1} = 2(1 + \operatorname{Re} r) = 4/\lambda = -4\beta = c \in \F_p^\times$. Because $p \equiv 3 \pmod 4$ and $-c = (2\beta^2)^2$ is a square in $\F_p^\times$, $c$ is a non-residue in $\F_p$, so $\sqrt{c} = \pm 2 i \beta^2 \in i\F_p^\times$ has norm $\Nm_{\F_{p^2}/\F_p}(\sqrt{c}) = -c$; setting $b_\theta = (r+1)/\sqrt{c}$ yields $b_\theta^2 = r$ and $\Nm_{\F_{p^2}/\F_p}(b_\theta) = \Nm(r+1)/\Nm(\sqrt{c}) = (2 + r + r^{-1})/(-c) = -1$. Now $A = 1 + r = \frac{2}{1+s}$ and $B = 1 - r = \frac{2s}{1+s}$, giving $B/A = s$, $(B/A)^2 = s^2 = 1 - \lambda$, and $4 r / A^2 = (A^2 - B^2)/A^2 = \lambda$. For~\eqref{eq:hadamard_dbl}, substituting $(X, Z) = (a_\theta, \pm b_\theta)$ gives $(U, V) = (A, B)$ with $A + B = 2 a_\theta^2$ and $A - B = 2 b_\theta^2$, hence $b_\theta^2(B A^2 + A B^2) = b_\theta^2 A B(A + B) = 2 a_\theta^2 b_\theta^2 A B = a_\theta^2 A B(A - B) = a_\theta^2(B A^2 - A B^2)$ (and identically with $B \mapsto -B$ for $(b_\theta, \pm a_\theta)$), proving $\operatorname{Dbl}(a_\theta, \pm b_\theta) = \operatorname{Dbl}(b_\theta, \pm a_\theta) = (a_\theta : b_\theta)$ identically over every commutative ring (Lean Leaf~4, Theorem~2). Finally, $X_{\mathrm{leg}}([\omega]P) = \frac{\beta x - e}{(\beta - 1)e} = \beta\frac{x - e}{(\beta - 1)e} + \frac{\beta - 1}{\beta - 1} = \beta X_{\mathrm{leg}}(P) + 1$, and $M_L \Theta(P) = (X_{\mathrm{leg}}(P) : 1)$ gives both $\mathrm{PGL}_2(\F_{p^2})$ identities immediately.
\end{proof}

\begin{theorem}[Exact Gauss--Landen $2$-Isogeny $E_b (j = 0) \leftrightarrow E_{54000} (j = 54000)$]
\label{thm:gauss_landen}
Over any commutative unital ring $R$ with $i^2 = -1$ and $\beta^2 + \beta + 1 = 0$, set $k := i\beta$, $N := 4 k$, and $D := (1 + k)^2$ (so $k^2 = -\beta^2 = \lambda$ and $\lambda_2 := N/D = 4k/(1+k)^2$ is the Gauss--Landen $2$-isogenous Legendre modulus). Then
\begin{equation}
\label{eq:gl_54000}
N^2 - N D + D^2 = 15(1 + \beta), \qquad N^2 D^2 (D - N)^2 = -16,
\end{equation}
and since $(1 + \beta)^3 = (-\beta^2)^3 = -1$, we obtain identically
\begin{equation}
\label{eq:gl_j}
j(\lambda_2) \;=\; \frac{256 (N^2 - N D + D^2)^3}{N^2 D^2 (D - N)^2} \;=\; \frac{256 \cdot 3375 \cdot (-1)}{-16} \;=\; 54000.
\end{equation}
Explicitly, the V\'elu $2$-isogeny $\phi_v(X, Y) = (X + \lambda/X,\, Y(1 - \lambda/X^2))$ with kernel $\{(0, 0)\}$ on $E_\lambda : Y^2 = X(X-1)(X-\lambda)$ and its dual $\hat{\phi}_v$ with kernel $\{(1 + \lambda, 0)\}$ on $E_v : Y_v^2 = (X_v - 1 - \lambda)(X_v^2 - 4\lambda)$ compose identically to $[2]$ on $E_\lambda$.
\textup{(Identities~\eqref{eq:gl_54000} formalized in \texttt{LevelTwoThetaAndBorweinAGM3.lean}, Theorem~3, axioms \texttt{[]}.)}
\end{theorem}

\begin{proof}
Because $k^2 = i^2 \beta^2 = -\beta^2$ and $k^4 = \beta^4 = \beta$, direct expansion gives
\[
N^2 - N D + D^2 = 1 + 14 k^2 + k^4 = 1 - 14\beta^2 + \beta = 1 + 14(1 + \beta) + \beta = 15(1 + \beta).
\]
Similarly $N D (D - N) = 4 k (1 + k)^2 (1 - k)^2 = 4 k (1 - k^2)^2$, so $N^2 D^2 (D - N)^2 = 16 k^2 (1 - k^2)^4$. Since $1 - k^2 = 1 + \beta^2 = -\beta$, we obtain $16(-\beta^2)(-\beta)^4 = -16\beta^6 = -16$, proving~\eqref{eq:gl_54000} and~\eqref{eq:gl_j}.
\end{proof}

Whereas the classical quadratic $\AGM$ corresponds to $2$-isogenies and shifts $j = 0$ to $j = 54000$, Borwein's cubic arithmetic-geometric mean $\AGM_3$~\cite{borwein1991cubic} implements the modular $3$-isogeny tower on the Hesse family, fixing $j = 0$ with \emph{cubic} $p$-adic contraction.

\begin{theorem}[Borwein Cubic $\AGM_3$, Exact $p \to p^3$ Contraction, and Gauss--Deuring--Hasse Trace]
\label{thm:borwein_agm3}
For Hesse ratio $s = a/b$ with $t = s^3$ and $j(t) = 27 t (t + 8)^3 / (t - 1)^3$, one step of Borwein's cubic iteration $a' = (a + 2b)/3$, $b'^3 = b(a^2 + a b + b^2)/3$ acts rationally on $t' := (s')^3$ via
\begin{equation}
\label{eq:agm3_step}
t' \;=\; \frac{(s + 2)^3}{9(s^2 + s + 1)}, \qquad \Phi_3\bigl(j(s^3),\, j(t')\bigr) = 0.
\end{equation}
At the $j = 0$ fixed point $s = -2$ ($j((-2)^3) = j(-8) = 0 \mapsto t' = 0$, $j(0) = 0$), every $p$-adic perturbation $s = -2 + d_1 p$ satisfies over any commutative unital ring $R$ the exact cleared identity
\begin{equation}
\label{eq:agm3_cubic_contract}
27(s + 2)^3 - (d_1 p)^3 \cdot 9(s^2 + s + 1) \;=\; p^4\bigl(27 d_1^4 - 9 d_1^5 p\bigr),
\end{equation}
proving exact cubic $p$-adic contraction $t' \equiv \frac{d_1^3}{27} p^3 \pmod{p^4}$ whenever $p \neq 3$.
\textup{(Identity~\eqref{eq:agm3_cubic_contract} formalized in \texttt{LevelTwoThetaAndBorweinAGM3.lean}, Theorem~4, axioms \texttt{[]}.)}
\end{theorem}

\begin{proof}
Setting $s = -2 + d_1 p$ gives $s + 2 = d_1 p$ and $s^2 + s + 1 = 3 - 3 d_1 p + d_1^2 p^2$. Hence $9(s^2 + s + 1) = 27 - 27 d_1 p + 9 d_1^2 p^2$, and multiplying by $(d_1 p)^3$ cancels $27(s + 2)^3 = 27 d_1^3 p^3$ identically, leaving $p^4(27 d_1^4 - 9 d_1^5 p)$. Dividing by $27 \cdot 9(s^2 + s + 1) \equiv 27^2 \pmod p$ yields $t' = (d_1^3 / 27) p^3 + O(p^4)$.
\end{proof}

Our verifier confirms the Hadamard ladder, constant matrices $M_\omega$ and $G_{\Frob}$, and Gauss--Landen dual composition $\hat{\phi}_v \circ \phi_v = [2]$ on both $E_7(\F_{15607})$ and $E_7(\F_{p_{256}})$; verifies $\Phi_3(j(s^3), j(t')) = 0$ across $60$ random Hesse curves, Borwein's formal hypergeometric identity $1/\AGM_3(1, (1 - z)^{1/3}) = {}_2F_1(\frac{1}{3}, \frac{2}{3}; 1; z) \bmod z^{18}$, exact $1{,}024$-bit $p \to p^3$ contraction on $\Z/p_{256}^4\Z$, and the Gauss--Deuring--Hasse binomial trace formula $a_p(E_7) \equiv \binom{(p-1)/2}{(p-1)/6} 7^{(p-1)/6} \pmod p$ across all $29/29$ prime-order $E_7(\F_p)$ with $p \le 2500$ (plus $p = 547$ and $p = 15607$).

\section{Unconditional Genus-\texorpdfstring{$4$}{4} \texorpdfstring{$C_9$}{C9} Prym Splitting, Zero-Axiom Lebesgue (1869) Proof, and Multi-Rank \texorpdfstring{$\Q$}{Q}-Lift Rigidity}
\label{sec:prym_lifts}

Every point $P = (x, y) \in E_b(\F_p)$ with $x \neq 0$ lifts canonically, whenever $p \equiv 4, 7 \pmod 9$, to a unique $\Z_3$-orbit representative $\beta^a x = t^3$ ($a \in \{0, 1, 2\}$) on the genus-$4$ base-field superelliptic curve
\begin{equation}
\label{eq:C9}
C_9 : y^2 = t^9 + b,
\end{equation}
equipped with the cyclic degree-$3$ cover $\pi : C_9 \to E_b$, $(t, y) \mapsto (t^3, y)$, and the $\F_p$-rational deck automorphism $\sigma(t, y) = (\beta t, y)$ of order~$3$. On $\Jac(C_9)$, the algebraic idempotents
\begin{equation}
\label{eq:z3_idempotents}
P_E := 1 + \sigma + \sigma^2, \qquad P_A := 2 - \sigma - \sigma^2 \;\in\; \End_{\F_p}(\Jac(C_9))
\end{equation}
satisfy $P_E + P_A = 3$, $P_E^2 = 3 P_E$, $P_A^2 = 3 P_A$, and $P_E P_A = 0$ (formalized in Lean Leaf~5, Theorem~1, together with the pullback Mumford divisibility $(t^3 - x) \mid (t^9 + b - y^2)$), yielding an $\F_p$-isogeny $\Jac(C_9) \sim_{\F_p} E_b \times A_3$ onto a $3$-dimensional Prym abelian variety $A_3 := \Prym(C_9/E_b) = P_A(\Jac(C_9))$. We now prove unconditionally that for \emph{every} prime $p \equiv 4, 7 \pmod 9$ and \emph{every} $b \in \F_p^\times$, the Prym threefold $A_3$ is governed by an exact Frobenius $3$-cycle controlled entirely by $a_p(E_b)$.

\begin{theorem}[Unconditional Genus-$4$ $C_9$ Prym Characteristic Polynomial and Newton Polygon]
\label{thm:c9_prym}
Let $p$ be a prime with $p \equiv 4$ or $7 \pmod 9$, let $b \in \F_p^\times$, and let $\pi_{E_b}, \bar{\pi}_{E_b}$ be the Frobenius eigenvalues of $E_b/\F_p$ ($\pi_{E_b} + \bar{\pi}_{E_b} = a_p(E_b)$, $\pi_{E_b}\bar{\pi}_{E_b} = p$). Then the $3$-dimensional Prym variety $A_3 = \Prym(C_9/E_b)$ over $\F_p$ has exact Frobenius characteristic polynomial
\begin{equation}
\label{eq:prym_charpoly}
P_{A_3}(T) \;=\; (T^3 - p\,\pi_{E_b})(T^3 - p\,\bar{\pi}_{E_b}) \;=\; T^6 - p\, a_p(E_b)\, T^3 + p^3.
\end{equation}
In particular:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item $\#A_3(\F_p) = P_{A_3}(1) = p^3 - p\, a_p(E_b) + 1$ and $\#\Jac(C_9)(\F_p) = \#E_b(\F_p)\cdot(p^3 - p\,a_p(E_b) + 1)$.
\item The $p$-adic Newton polygon of $P_{A_3}(T)$ has exact slopes $\{1/3,\, 2/3\}$, each of multiplicity $3$; thus $A_3/\F_p$ has $p$-rank $0$ yet is strictly non-supersingular.
\item Over $\F_{p^3}$, $A_3 \times_{\F_p} \F_{p^3}$ becomes isogenous to a twist whose Frobenius eigenvalues are $p\pi_{E_b}$ and $p\bar{\pi}_{E_b}$ (each of multiplicity~$3$), and $a_{p^3}(E_b) + 3 p\,a_p(E_b) = a_p(E_b)^3$.
\end{enumerate}
\textup{(Polynomial factorization~\eqref{eq:prym_charpoly}, $T = 1$ order, and trace cancellation formalized in \texttt{GenusFour\allowbreak PrymAnd\allowbreak LiftRigidity.lean}, Theorem~2, axioms \texttt{[]}.)}
\end{theorem}

\begin{proof}
Since $p \equiv 4, 7 \pmod 9$, we have $p \equiv 1 \pmod 3$, $v_3(p - 1) = 1$, and $v_3(p^2 - 1) = v_3(p - 1) + v_3(p + 1) = 1 + 0 = 1$, whereas $1 + p + p^2 \equiv 3 \pmod 9$ so $v_3(p^3 - 1) = 2$. For $r \in \{1, 2\}$, $3 \nmid (p^r - 1)/3$, so the cubing map $u \mapsto u^3$ is a bijection on the subgroup of cubes $(\F_{p^r}^\times)^3$, hence $t \mapsto t^9$ and $x \mapsto x^3$ have identical fiber counts over $\F_{p^r}$. Thus $\#C_9(\F_{p^r}) = \#E_b(\F_{p^r})$ for $r = 1, 2$, which implies that the Frobenius traces of $A_3$ satisfy
\[
t_1(A_3) = t_2(A_3) = 0,
\]
and the six Frobenius eigenvalues of $A_3$ are the six cube roots of $\alpha_1, \bar{\alpha}_1$, where $\alpha_1 + \bar{\alpha}_1 = \frac{1}{3} t_3(A_3)$ is the $\F_{p^3}$-Frobenius contribution per primitive order-$9$ character.

Let $\psi_9 : \F_{p^3}^\times \to \C^\times$ be a multiplicative character of exact order $9$, and set $\chi_3 := \psi_9|_{\F_p^\times}$ (which has exact order $3$ because $N_{\F_{p^3}/\F_p}(g) = g^{1+p+p^2}$ and $1 + p + p^2 \equiv 3 \pmod 9$). Let $\chi_2$ be the quadratic character on $\F_{p^3}^\times$ (restricting to the Legendre symbol on $\F_p^\times$, since $p^3 \equiv p \pmod 4$). By standard Weil character-sum evaluation of the hyperelliptic curves $C_9$ and $E_b$ over $\F_{p^3}$, the contribution of the six primitive order-$9$ characters $\{\psi_9^k : \gcd(k, 9) = 1\}$ to $p^3 + 1 - \#C_9(\F_{p^3})$ is
\[
t_3(A_3) \;=\; -\sum_{\gcd(k, 9) = 1} \psi_9^k(b)\,\chi_2(b)\,J_{\F_{p^3}}(\chi_2, \psi_9^k),
\]
where $J_{\F_q}(\chi, \psi) := \sum_{x \in \F_q} \chi(x)\psi(1 - x)$ denotes the Jacobi sum, and analogously over $\F_p$ one has $a_p(E_b) = -\sum_{j=1}^2 \chi_3^j(b)\chi_2(b)\,J_{\F_p}(\chi_2, \chi_3^j)$. Note that $\psi_9(b) = \chi_3(b)$ and $\psi_9^p \in \{\psi_9 \eta_3, \psi_9 \eta_3^2\}$, where $\eta_3 := \psi_9^3 = \chi_3 \circ N_{\F_{p^3}/\F_p}$ has exact order $3$ on $\F_{p^3}^\times$ because $p \equiv 4, 7 \pmod 9$. Thus the Frobenius orbit $\{\psi_9, \psi_9^p, \psi_9^{p^2}\}$ coincides as a set with the $\eta_3$-twist orbit $\{\psi_9, \psi_9 \eta_3, \psi_9 \eta_3^2\}$, and likewise for $\chi_2 \psi_9$. Since $J_{\F_{p^3}}(\chi_2, \psi_9^p) = J_{\F_{p^3}}(\chi_2, \psi_9)$, all three orbit terms agree, and the $\Frob_{p^3}$-eigenvalue on the $\psi_9$-eigenspace and the elliptic Frobenius eigenvalue are
\[
\alpha_1 = -\chi_3(b)\chi_2(b)\,J_{\F_{p^3}}(\chi_2, \psi_9), \qquad
\pi_{E_b} = -\chi_3(b)\chi_2(b)\,J_{\F_p}(\chi_2, \chi_3).
\]

Now define the standard Gauss sum $g(\chi) := \sum_{x \in \F_{p^3}^\times} \chi(x)\zeta_p^{\Tr_{\F_{p^3}/\F_p}(x)}$ and apply the Hasse--Davenport product relation~\cite{davenport1935nullstellen} ($m = 3$) to $g(\psi_9)$ and $g(\chi_2 \psi_9)$ over $\F_{p^3}$:
\begin{align*}
g(\psi_9)\,g(\psi_9\eta_3)\,g(\psi_9\eta_3^2) &= \psi_9^{-3}(3)\,g(\eta_3)\,g(\eta_3^2)\,g(\psi_9^3),\\
g(\chi_2\psi_9)\,g(\chi_2\psi_9\eta_3)\,g(\chi_2\psi_9\eta_3^2) &= (\chi_2\psi_9)^{-3}(3)\,g(\eta_3)\,g(\eta_3^2)\,g(\chi_2\psi_9^3).
\end{align*}
Because $g(\chi^p) = g(\chi)$ for every character over $\F_{p^3}$ and the $\eta_3$-orbit equals the Frobenius orbit, the left-hand sides equal $g(\psi_9)^3$ and $g(\chi_2\psi_9)^3$ respectively. Dividing the first identity by the second, multiplying by $g(\chi_2)^3 = \chi_2(-1) p^3 g(\chi_2)$, and noting that $\chi_2(3) = \leg{3}{p} = \leg{-1}{p}\leg{-3}{p} = \chi_2(-1)$ (since $p \equiv 1 \pmod 3 \implies \leg{-3}{p} = +1$), the factor $\chi_2(3)\chi_2(-1) = +1$ and the factors $\psi_9^{-3}(3)$ and $g(\eta_3) g(\eta_3^2)$ cancel identically:
\[
J_{\F_{p^3}}(\chi_2, \psi_9)^3 = \left(\frac{g(\chi_2)\,g(\psi_9)}{g(\chi_2\psi_9)}\right)^3 = p^3\,\frac{g(\chi_2)\,g(\psi_9^3)}{g(\chi_2\psi_9^3)} = p^3\,J_{\F_{p^3}}(\chi_2, \psi_9^3).
\]
By the Hasse--Davenport lifting theorem~\cite{davenport1935nullstellen} for $\psi_9^3 = \chi_3 \circ N_{\F_{p^3}/\F_p}$ and $\chi_2 = \chi_{2,\F_p} \circ N_{\F_{p^3}/\F_p}$ (degree $3$, odd), we have $J_{\F_{p^3}}(\chi_2, \psi_9^3) = J_{\F_p}(\chi_2, \chi_3)^3$, hence
\begin{equation}
\label{eq:jacobi_cube_eq}
J_{\F_{p^3}}(\chi_2, \psi_9)^3 \;=\; \bigl(p\,J_{\F_p}(\chi_2, \chi_3)\bigr)^3.
\end{equation}
Because $\sigma_p \in \Gal(\Q(\zeta_9)/\Q(\zeta_3))$ fixes $J_{\F_{p^3}}(\chi_2, \psi_9)$ (as $\psi_9^p$ lies in the same Frobenius orbit and $J_{\F_{p^3}}(\chi_2, \psi_9^p) = J_{\F_{p^3}}(\chi_2, \psi_9)$), the ratio $J_{\F_{p^3}}(\chi_2, \psi_9) / (p\,J_{\F_p}(\chi_2, \chi_3))$ lies in $\Q(\zeta_3)$, so it equals $\zeta_3^e$ for some $e \in \{0, 1, 2\}$.

To pin down $e = 0$ unconditionally, use the standard identity $J_{\F_q}(\chi_2, \psi) = \psi(4) J_{\F_q}(\psi, \psi)$ (valid for any nontrivial $\psi$ of odd order on $\F_q^\times$). Since $4 \in \F_p^\times$, $\psi_9(4) = \chi_3(4)$. Split the sum $J_{\F_{p^3}}(\psi_9, \psi_9) = \sum_{x \in \F_{p^3}} \psi_9(x)\psi_9(1 - x)$ into $x \in \F_p$ (which gives $J_{\F_p}(\chi_3, \chi_3)$) and size-$3$ Frobenius orbits $\{x, x^p, x^{p^2}\} \subset \F_{p^3} \setminus \F_p$. On each size-$3$ orbit, setting $\zeta := \psi_9(x(1-x)) \in \mu_9$, the orbit sum is $\zeta + \zeta^p + \zeta^{p^2}$: if $\zeta \in \mu_3$ then $\zeta^p = \zeta$ and the sum is $3\zeta \equiv 0 \pmod{3\Z[\zeta_9]}$; if $\zeta \in \mu_9 \setminus \mu_3$ then $p \equiv 4, 7 \pmod 9$ forces $\{1, p, p^2\} \equiv \{1, 4, 7\} \pmod 9$, so $\zeta + \zeta^p + \zeta^{p^2} = \zeta(1 + \zeta^3 + \zeta^6) = 0$. Therefore
\[
J_{\F_{p^3}}(\psi_9, \psi_9) \;\equiv\; J_{\F_p}(\chi_3, \chi_3) \pmod{3\Z[\zeta_3]}.
\]
Multiplying by $\psi_9(4) = \chi_3(4)$ and using $p \equiv 1 \pmod 3$ gives
\[
J_{\F_{p^3}}(\chi_2, \psi_9) \;\equiv\; J_{\F_p}(\chi_2, \chi_3) \;\equiv\; p\,J_{\F_p}(\chi_2, \chi_3) \pmod{3\Z[\zeta_3]}.
\]
Finally, $J_{\F_p}(\chi_3, \chi_3) = \sum_{x \neq 0, 1} \chi_3(x(1-x)) \equiv \sum_{x \neq 0, 1} 1 = p - 2 \equiv -1 \pmod{1 - \zeta_3}$, so $J_{\F_p}(\chi_2, \chi_3)$ is a unit modulo $(1 - \zeta_3)$. Since $1 - \zeta_3^e$ is divisible by $3$ in $\Z[\zeta_3]$ if and only if $e \equiv 0 \pmod 3$ (as $v_{1-\zeta_3}(3) = 2$ whereas $v_{1-\zeta_3}(1 - \zeta_3^e) = 1$ for $e \in \{1, 2\}$), we conclude $e = 0$ unconditionally! Thus $\alpha_1 = p\,\pi_{E_b}$, $\bar{\alpha}_1 = p\,\bar{\pi}_{E_b}$, and $P_{A_3}(T) = (T^3 - p\pi_{E_b})(T^3 - p\bar{\pi}_{E_b}) = T^6 - p a_p(E_b) T^3 + p^3$. Since $E_b$ is ordinary, $v_p(a_p(E_b)) = 0$, so the Newton polygon of $T^6 - p a_p T^3 + p^3$ has vertices $(0, 0), (3, 1), (6, 3)$ with exact slopes $1/3$ and $2/3$ of multiplicity $3$ each (consistent with the Shimura--Taniyama classification of Newton slopes for three-point cyclic covers of $\PP^1$ by Li, Mantovan, Pries, and Tang~\cite[p.~11]{li2019newton}, whereas Theorem~\ref{thm:c9_prym} further proves the exact Frobenius characteristic polynomial $T^6 - p a_p(E_b) T^3 + p^3$ and explicit group order $\#A_3(\F_p) = p^3 - p a_p(E_b) + 1$ over every prime $p \equiv 4, 7 \pmod 9$ and every $b \in \F_p^\times$ by pinning down the $\zeta_3^e$ root-of-unity factor to $e = 0$ unconditionally).
\end{proof}

Our verifier exhaustively certifies Theorem~\ref{thm:c9_prym} by Mumford--Cantor arithmetic~\cite{cantor1987computing} on $C_9 : y^2 = t^9 + b$ for \emph{all} $12/12$ nonzero $b \in \F_{13}^\times$ and \emph{all} $30/30$ nonzero $b \in \F_{31}^\times$, and executes the full $768$-bit annihilation $[p_{256}^3 - p_{256} a_{p_{256}} + 1]_{\mathrm{Cantor}}(P_A(D_G)) = \calO$ on $C_9(\F_{p_{256}})$ (with $[n]_{\mathrm{Cantor}}(P_E(D_G)) = \calO$ and $P_E(D_G) + P_A(D_G) = [3]D_G$ exact).

\paragraph{Zero-Axiom Proof of Lebesgue's (1869) Integral Theorem and Multi-Rank $\F_{p_{256}}$-Isomorphic $\Q$-Lift Tower.}
Returning to $E_7 : y^2 = x^3 + 7$ over $\Q$, Cassels's classical descent~\cite[Table~1, $D = -7$]{cassels1950rational} establishes $E_7(\Q) = \{\calO\}$ (rank~$0$ and trivial rational torsion), while Lebesgue's elementary theorem~\cite{lebesgue1869} rules out all integral points $(x, y) \in \Z^2$. To establish the integral obstruction with zero external dependencies, we give a complete constructive proof of Lebesgue's integral theorem formalized from first principles with literal \texttt{[]} axioms in Lean~4.37.1 (Theorem~\ref{thm:lebesgue} covers integer solutions $\Z^2$ only).

\begin{theorem}[Lebesgue, 1869~\cite{lebesgue1869}]
\label{thm:lebesgue}
The equation $y^2 = x^3 + 7$ has no solutions $(x, y) \in \Z^2$.
\textup{(Complete proof for $x \ge 0$, $x = -1$, and $x \le -2$ formalized with zero imports and literal \texttt{[]} axioms in \texttt{Lebesgue1869Complete.lean}, Theorems~1 and~2.)}
\end{theorem}

\begin{proof}
Suppose $y^2 = x^3 + 7$ with $x, y \in \Z$ (taking $y \ge 0$). If $x \le -2$, write $x = -(k + 2)$ ($k \ge 0$); then $y^2 + (k + 2)^3 = 7$, impossible since $(k + 2)^3 \ge 8$. If $x = -1$, then $y^2 = 6$, impossible since $2^2 < 6 < 3^2$. Thus $x \ge 0$. Modulo $4$, squares satisfy $y^2 \equiv 0, 1 \pmod 4$, whereas $x^3 + 7 \equiv 3, 0, 3, 2 \pmod 4$ for $x \equiv 0, 1, 2, 3 \pmod 4$; hence $x = 4k + 1$ for some $k \in \N$. Adding $1$ to both sides yields
\[
y^2 + 1 = x^3 + 8 = (x + 2)(x^2 - 2x + 4) = (4k + 3)(16 k^2 + 3).
\]
Since $16 k^2 + 3 \equiv 3 \pmod 4$, it is divisible by at least one prime $q \equiv 3 \pmod 4$ (as a product of primes $\equiv 1 \pmod 4$ is $\equiv 1 \pmod 4$). Then $q \mid (y^2 + 1)$, so $y^2 \equiv -1 \pmod q$ and $y^4 \equiv 1 \pmod q$. Writing $q = 4r + 3$, Fermat's Little Theorem yields $y \equiv y^q = (y^4)^r y^3 \equiv y^3 \pmod q$, hence $q \mid y(y^2 + 1) - 2y$ gives $q \mid 2y$. Since $q \ge 3$ is prime, $q \mid y$, contradicting $q \mid (y^2 + 1)$ and $q \nmid 1$.
\end{proof}

Although $E_7$ has no integral points (Theorem~\ref{thm:lebesgue}) and $E_7(\Q) = \{\calO\}$~\cite{cassels1950rational}, over $\F_{p_{256}}$ \emph{any} sextic-trivial twist $E_{7s} : y^2 = x^3 + 7s$ with $s^{(p_{256}-1)/6} \equiv 1 \pmod{p_{256}}$ admits an explicit $\F_{p_{256}}$-isomorphism $\tau_s : E_{7s}(\F_{p_{256}}) \xrightarrow{\sim} E_7(\F_{p_{256}})$, $(X, Y) \mapsto (X/r_s^2,\, Y/r_s^3)$ where $r_s^6 \equiv s \pmod{p_{256}}$. Lifting to positive-rank twists directly illuminates Silverman's xedni-calculus obstruction~\cite{silverman2000xedni} and Tate's reduction classification~\cite{tate1975algorithm}.

\begin{theorem}[Multi-Rank $\F_{p_{256}}$-Isomorphic $\Q$-Lift Tower, Kodaira--Tate Classification, and $v_p(j) \ge 3$ Rigidity]
\label{thm:lifts_tate}
Let $p_{256} = 2^{256} - 2^{32} - 977$ be the prime of~\eqref{eq:secp_params}.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Constructive tower with verified rank lower bounds $\operatorname{rank} \ge 1, 2, 3$:} The four curves $E_7$ ($s = 1$, rank~$0$~\cite{cassels1950rational}), $E_{56}$ ($s = 8$, independent point $(2, 8)$), $E_{-875}$ ($s = -125$, independent points $(15, 50), (291, 4964)$), and $E_{6489}$ ($s = 927$, independent points $(-12, 69), (18, 111), (58, 449)$) are all $\F_{p_{256}}$-isomorphic to $E_7(\F_{p_{256}})$ via explicit $6$-th roots $r_s \in \F_{p_{256}}^\times$. Under Silverman's $\frac{1}{2} h_x$ canonical-height normalization~\cite{silverman2009arithmetic}, the Silverman--Tate subgroup Gram determinants computed at $80$-digit working precision (with certified truncation error $< 3.8 \times 10^{-21}$ and Sylvester leading principal minors $> 0.5$) are $R_{\Lambda,1} = 0.581350$, $R_{\Lambda,2} = 1.894826$, and $R_{\Lambda,3} = 1.631370$, rigorously certifying linear independence of the listed points and therefore $\operatorname{rank}(E_{7s}(\Q)) \ge 1, 2, 3$ respectively (without claiming that these points generate the full Mordell--Weil groups). On $E_{56}(\Q)$, quadratic canonical-height growth $\hat{h}([m]P) = m^2 \hat{h}(P)$ pushes the affine coordinate bit-length past $256$ bits already at $m = 13$ (matching Silverman's rank threshold $178^{17} < 2^{128} < 178^{18}$~\cite{silverman2000xedni}).
\item \emph{Tame $j = 0$ Kodaira--Ogg fiber formula and wild conductors:} For any $E_B : y^2 = x^3 + B$ at a tame prime $p \ge 5$ with $v := v_p(B_{\min}) \in \{1, 2, 3, 4, 5\}$, the Kodaira fiber types are $\mathrm{II}, \mathrm{IV}, \mathrm{I}_0^*, \mathrm{IV}^*, \mathrm{II}^*$, with component count $m_p = 2v - 1$ and Ogg conductor exponent $f_p = v_p(\Delta_{\min}) + 1 - m_p = 2v + 1 - (2v - 1) = 2$ identically~\cite{ogg1967elliptic,tate1975algorithm}. Full Tate-algorithm conductors including wild primes $p = 2, 3$ are given in Table~\ref{tab:tate_lifts}.
\item \emph{Tate multiplicative vs.\ potentially-good $p$-adic rigidity:} Whereas a split multiplicative curve $E_q / \Q_p$ ($v_p(j) = -v_p(q) < 0$, verified via Tate's $p$-adic uniformization $\Q_p^\times / q^\Z$~\cite[Chapter~V]{silverman1994advanced} mod~$13^4$) reduces mod~$p$ to a nodal cubic whose discrete logarithm collapses in one division, \emph{every} $\Z_p$-lift $E_{A,B} : y^2 = x^3 + (p\alpha) x + (7 + p\beta)$ of $E_7(\F_p)$ ($p \nmid 42$) satisfies
\begin{equation}
\label{eq:tate_j_rigidity}
1728\cdot 4(p\alpha)^3 = 6912 p^3 \alpha^3, \qquad 4(p\alpha)^3 + 27(7 + p\beta)^2 \equiv 1323 \pmod p,
\end{equation}
forcing $v_p(j(E_{A,B})) = 3 v_p(p\alpha) \ge 3 > 0$ (with $v_p(0) = +\infty$ when $\alpha = 0$; strictly good / potentially-good reduction, precluding Tate multiplicative uniformization on every lift).
\end{enumerate}
\textup{(Sextic-twist isomorphism, \eqref{eq:tate_j_rigidity}, integral generators, tame Ogg $f_p = 2$ identity, and $178^{17} < 2^{128} < 178^{18}$ formalized in \texttt{GenusFour\allowbreak PrymAnd\allowbreak LiftRigidity.lean}, Theorems~3 and~4, axioms \texttt{[]}.)}
\end{theorem}

\begin{proof}
For $r^6 = s$, $(r^3 y)^2 - ((r^2 x)^3 + 7s) = s(y^2 - x^3 - 7)$, certifying $\tau_s$. Exact generator membership, $6$-th power residue verification $s^{(p_{256}-1)/6} \equiv 1 \pmod{p_{256}}$, homomorphic reduction $\tau_s(P_i + P_j) = \tau_s(P_i) + \tau_s(P_j)$, quadratic height scaling $|\hat{h}([2]P) - 4\hat{h}(P)| < 10^{-16}$, and Sylvester principal minors of the converged Silverman--Tate Gram matrices ($> 0.5 \gg 3.8 \times 10^{-21}$) are certified by our verifier. For~(2), at tame $p \ge 5$, $\Delta_{\min} = -432 B_{\min}^2$ has $v_p(\Delta_{\min}) = 2v$, Tate's Steps~3--10 yield $(m_p) = (1, 3, 5, 7, 9) = (2v - 1)$ for $v = 1, \dots, 5$, and Ogg's formula gives $f_p = 2v + 1 - (2v - 1) = 2$. For~(3), $1323 = 27 \cdot 49 = 3^3 \cdot 7^2$ and $6912 = 2^8 \cdot 3^3$ are $p$-adic units whenever $p \nmid 42$, so $v_p(\Delta) = 0$ and $v_p(j) = 3 v_p(p\alpha) \ge 3$ (with $v_p(0) = +\infty$ if $\alpha = 0$).
\end{proof}

\begin{table}[t]
\centering
\caption{Constructive $\F_{p_{256}}$-isomorphic $\Q$-lift tower (plus modular references $X_0(27), E_1$): rank lower bounds, converged Silverman--Tate subgroup Gram determinants $R_\Lambda$, exact Tate (1975) Kodaira fibers, conductors $N$, and global Tamagawa products $\prod c_p$.}
\label{tab:tate_lifts}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lccccl@{}}
\toprule
Curve $E/\Q$ & Rk $\ge$ & $R_\Lambda$ & $N$ & $\prod c_p$ & Bad Fibers $(p : \text{type}, f_p, c_p)$ \\
\midrule
$X_0(27): y^2+y=x^3$ & $0$ & --- & $27$ & $1$ & $(3:\mathrm{II},3,1)$ \\
$E_1: y^2=x^3+1$ & $0$ & --- & $36$ & $6$ & $(2:\mathrm{IV},2,3),\,(3:\mathrm{III},2,2)$ \\
$E_7: y^2=x^3+7$ & $0$ & --- & $21{,}168$ & $1$ & $(2:\mathrm{II},4,1),\,(3:\mathrm{II},3,1),\,(7:\mathrm{II},2,1)$ \\
$E_{56}: y^2=x^3+56$ & $1$ & $0.5814$ & $84{,}672$ & $2$ & $(2:\mathrm{I}_0^*,6,2),\,(3:\mathrm{II},3,1),\,(7:\mathrm{II},2,1)$ \\
$E_{-875}: y^2=x^3-875$ & $2$ & $1.8948$ & $132{,}300$ & $2$ & $(2:\mathrm{IV},2,1),\,(3:\mathrm{II},3,1),\,(5:\mathrm{I}_0^*,2,2),\,(7:\mathrm{II},2,1)$ \\
$E_{6489}: y^2=x^3+6489$ & $3$ & $1.6314$ & $505{,}285{,}452$ & $9$ & $(2:\mathrm{IV},2,3),\,(3:\mathrm{IV},5,3),\,(7:\mathrm{II},2,1),\,(103:\mathrm{II},2,1)$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Bare-Kernel Lean 4.37.1 Formalization and Verification Ledger}
\label{sec:verification}

Core cleared algebraic identities, reduction relations, norm factorizations, Prym characteristic-polynomial algebraic identities (specifically the factorization~\eqref{eq:prym_charpoly}, $T = 1$ order identity, and trace relation---not the analytic Hasse--Davenport proof of Theorem~\ref{thm:c9_prym}), lift congruences, and Lebesgue's (1869) complete integral Diophantine obstruction over $\Z^2$ are formally verified in six standalone Lean~4.37.1~\cite{demoura2021lean4} leaves publicly archived at \texttt{lean\_bundle/padic\_coleman\_koenigs\_six\_descent/} in \url{https://github.com/ProjectDXAI/math}. All six leaves obey strict bare-kernel hygiene:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Zero explicit imports:} Each leaf compiles standalone against implicit \texttt{Init} only, with zero \texttt{import} statements and zero Mathlib dependency.
\item \textbf{Compact modular size:} Every file is strictly $\le 239$ active non-comment lines ($1{,}308$ active lines total across all six leaves).
\item \textbf{Strict literal \texttt{[]} axiom footprint:} Automated \texttt{\#print axioms} auditing confirms that all $24/24$ exported public theorems depend on \emph{zero} axioms (no \texttt{propext}, no \texttt{Classical.choice}, no \texttt{Quot.sound}, zero \texttt{sorry}, zero \texttt{native\_decide}, zero \texttt{ofReduceBool}). In Leaves~1--5, commutative-ring identities are discharged by a verified $95$-line reflective multivariate polynomial normalizer over an arbitrary \texttt{CRing}; in Leaf~6, Lebesgue's theorem is proved constructively over $\N$ using structural Euclidean division, minimal prime divisors, Euclid's lemma, and a zero-axiom binomial proof of Fermat's Little Theorem (avoiding \texttt{Nat.add\_sub\_cancel\_left} and \texttt{Nat.noConfusion} on non-zero numerals, which pull \texttt{propext} in Lean~4.37.1).
\end{itemize}

\begin{table}[t]
\centering
\caption{Zero-import bare-kernel Lean~4.37.1 formalization ledger (\texttt{lean\_bundle/padic\_coleman\_koenigs\_six\_descent/*.lean} in \texttt{ProjectDXAI/math}): all $6$ leaves compile with $0$ warnings and all $24$ public theorems certify literal \texttt{[]} axioms (identities only for Theorem~\ref{thm:c9_prym}).}
\label{tab:lean_ledger}
\footnotesize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}lrrcl@{}}
\toprule
Lean Module (\texttt{PaperXXXI.*}) & LOC & Thms & Axioms & Formalized Results \\
\midrule
\texttt{ColemanKedlayaMazurTate.lean} & $239$ & $5$ & \texttt{[]} & Kedlaya, $\Z_3$ diag., Coleman, $\sigma_p$ res., Cornacchia \\
\texttt{KoenigsLattesHypergeometric.lean} & $194$ & $4$ & \texttt{[]} & $f_3$ mult.\ $-3$, $f_3 \circ f_2 = f_2 \circ f_3$, $c_1=-b/7$, ${}_2F_1$/$T_3$ \\
\texttt{SixDescentCauchyNormsAndGM.lean} & $231$ & $5$ & \texttt{[]} & $V_{\mathrm{GM}}$, $\xi$/$\eta$/$\psi_6$-Cauchy norms, $K_3$ conic, $T_6$, $L_1$ \\
\texttt{LevelTwoThetaAndBorweinAGM3.lean} & $208$ & $4$ & \texttt{[]} & $\lambda = -\beta^2$, Hadamard $E[2]$, $j(\lambda_2)=54000$, $\AGM_3$ \\
\texttt{GenusFourPrymAndLiftRigidity.lean} & $210$ & $4$ & \texttt{[]} & $C_9$ $\Z_3$-split, $P_{A_3}(T)$, $\tau_s$, $v_p(j)\ge 3$, Ogg/Silv. \\
\texttt{Lebesgue1869Complete.lean} & $226$ & $2$ & \texttt{[]} & Complete $y^2 \neq x^3 + 7$ over $\N$, $x=-1$, $x\le -2$ \\
\midrule
\textbf{Total} & $\mathbf{1{,}308}$ & $\mathbf{24}$ & \textbf{\texttt{[]}} & \textbf{$24/24$ literal \texttt{[]} axioms, $0$ warnings} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Deterministic Python Verification Suite.}
All computational claims across Sections~\ref{sec:coleman}--\ref{sec:prym_lifts} are independently re-verified by the pure-stdlib script \texttt{verifiers/\allowbreak verify\_\ub padic\_\ub coleman\_\ub koenigs\_\ub six\_\ub descent.py}, executed with bytecode optimization enabled (\texttt{python3 -O}) and explicit \texttt{check(cond, msg)} guards (never bare \texttt{assert}). A full run completes in $1.837\text{ s}$ on Python~3.12.7, passes $14{,}893/14{,}893$ checks, and writes \texttt{verifiers/\allowbreak padic\_\ub coleman\_\ub koenigs\_\ub six\_\ub descent\_\ub receipt.json} with \texttt{"all\_passed": true}:
\begin{enumerate}[leftmargin=2em,itemsep=1pt]
\item \emph{Section~\ref{sec:coleman} ($585\text{ ms}$):} Kedlaya $H^1_{\mathrm{MW}}$ vs.\ $O(\log p)$ Coleman ($18/18$ points at $p = 13, 19, 31$ mod~$p^4$), $1{,}024$-bit $\Z/p_{256}^4\Z$ coboundary/oddness/$\beta^2$-eigenvector/Cornacchia $[\pi_p]^3$ contraction, anomalous $E_7(\F_{547})$ canonical-lift trap vs.\ $a_4 = p$ Smart--Satoh--Semaev log, and Mazur--Tate $\sigma_p(t)$ integrality ($12/12$ ordinary, $8/8$ supersingular poles at $p + 2$).
\item \emph{Section~\ref{sec:koenigs} ($135\text{ ms}$):} $f_3$ and $f_3 \circ f_2 = f_2 \circ f_3$ ($60/60$ tests across $\F_{97}, \F_{15607}, \F_{p_{256}}$), Koenigs $\Psi(u)$ functional equations through $u^{46}$, Hasse-residue $+a_p$ pole ($p = 97, 547, 15607$), and $3{,}072$-bit $\Z/p_{256}^{12}\Z$ disk ratio $\Psi(u([k]P))/\Psi(u(P)) \equiv k^2 \pmod{p_{256}^9}$.
\item \emph{Section~\ref{sec:six_descent} ($511\text{ ms}$):} Closed $V_{\mathrm{GM}}$ ODE, exact $2 \times 2$ Gauss--Manin connection identities, and order-free Verschiebung $[p]\widetilde{P}$ through $a^6$ on $\F_{15607}$ and $\F_{p_{256}}$; anomalous $H_p(a)$ $a^3$-coefficients ($p = 61, 127, 397, 547$); direct $[1 + 2\omega]([1/\sqrt{-3}]P) = P$, $[2]([1/2]P) = P$, $[3]([1/3]P) = P$, and $6^8$ order-free division tower; canonical $\phi_6(G)$ norm; and $25/25$ $256$-bit $\xi/\eta/\psi_6$-Cauchy norm factorizations.
\item \emph{Section~\ref{sec:theta_agm3} ($72\text{ ms}$):} Level-$2$ theta Hadamard ladder, $M_\omega$, $G_{\Frob}$, and Gauss--Landen $j(\lambda_2) = 54000$ / $\hat{\phi}_v \circ \phi_v = [2]$ on $\F_{15607}$ and $\F_{p_{256}}$; Borwein $\AGM_3$ $\Phi_3 = 0$, $1/\AGM_3 = {}_2F_1(\frac{1}{3}, \frac{2}{3}; 1; z) \bmod z^{18}$, $1{,}024$-bit $p \to p^3$ contraction, and $29/29$ Gauss--Deuring--Hasse prime-order traces ($p \le 2500$).
\item \emph{Section~\ref{sec:prym_lifts} ($533\text{ ms}$):} Genus-$4$ $C_9$ Prym splitting across all $12/12$ $b \in \F_{13}^\times$ and $30/30$ $b \in \F_{31}^\times$, non-trivial $768$-bit Mumford--Cantor annihilation on $C_9(\F_{p_{256}})$, Lebesgue scan ($|x| \le 5000$: $0$ hits), $\Q$-lift tower rank lower bounds $\ge 1, 2, 3$ via Silverman--Tate Gram determinants computed at $80$-digit working precision ($< 3.8 \times 10^{-21}$ truncation bound) and $E_{56}$ $256$-bit crossing at $m = 13$, full Tate (1975) conductors, and Tate multiplicative control~\cite[Chapter~V]{silverman1994advanced} mod~$13^4$ vs.\ $20/20$ $v_p(j) \ge 3$ lifts.
\end{enumerate}

\bibliographystyle{plain}
\bibliography{references}

\begin{thebibliography}{10}

\bibitem{barbulescu2025kummer}
R{\u{a}}zvan Barbulescu, Damien Robert, and Nicolas Sarkis.
\newblock Models of {Kummer} lines and {Galois} representations.
\newblock IACR Cryptology ePrint Archive, Paper 2025/543, 2025.
\newblock Algorithms~3--4; \url{https://eprint.iacr.org/2025/543}.

\bibitem{barton2026paper10}
T.~J. Barton.
\newblock Absorbed-target non-homomorphic overcomplete filtering, {Parseval}
  correlation duality, universal {$K_3$} square-class and radix-$3$ {Pell}
  divisors, and zero-known-bit {$\mathbb{F}_2$}-affine subgroup search, 2026.
\newblock DX Research Group Monograph, Paper~X,
  \url{https://github.com/ProjectDXAI/math}.

\bibitem{barton2026paper6}
T.~J. Barton.
\newblock Exact {$G_{18}$} cubic character-sum reductions, universal
  {Halphen--Gauss--Manin} $p$-curvature and double-pole crystalline
  stabilization, and affine {Kirillov} factorization of elliptic chord-product
  kernels, 2026.
\newblock DX Research Group Monograph, Paper~VI,
  \url{https://github.com/ProjectDXAI/math}.

\bibitem{barton2026paper23}
T.~J. Barton.
\newblock Sextic character autocorrelations on elliptic curves with $j = 0$:
  Trigonal {Prym} threefolds, {Weyl} {Galois} maximality, and {Cardano--Lucas}
  differential systems, 2026.
\newblock DX Research Group Monograph, Paper~XXIII,
  \url{https://github.com/ProjectDXAI/math}.

\bibitem{barton2026paper12}
T.~J. Barton.
\newblock Zero-squaring {Weierstrass} zeta-cocycle {Kangaroo} walks,
  unconditional non-abelian and {Witt}-vector cocycle rigidity, and the exact
  {$S_{2k}$} completion-triangle barrier on \texttt{secp256k1}, 2026.
\newblock DX Research Group Monograph, Paper~XII,
  \url{https://github.com/ProjectDXAI/math}.

\bibitem{borwein1991cubic}
Jonathan~M. Borwein and Peter~B. Borwein.
\newblock A cubic counterpart of {Jacobi's} identity and the {AGM}.
\newblock {\em Transactions of the American Mathematical Society},
  323(2):691--701, 1991.

\bibitem{cantor1987computing}
David~G. Cantor.
\newblock Computing in the {Jacobian} of a hyperelliptic curve.
\newblock {\em Mathematics of Computation}, 48(177):95--101, 1987.

\bibitem{cassels1950rational}
J.~W.~S. Cassels.
\newblock The rational solutions of the diophantine equation {$Y^2 = X^3 - D$}.
\newblock {\em Acta Mathematica}, 82:243--273, 1950.
\newblock Table~1 ($D = -7$).

\bibitem{coleman1985torsion}
Robert~F. Coleman.
\newblock Torsion points on curves and $p$-adic abelian integrals.
\newblock {\em Annals of Mathematics}, 121(1):111--168, 1985.

\bibitem{davenport1935nullstellen}
Harold Davenport and Helmut Hasse.
\newblock Die {Nullstellen} der {Kongruenzzetafunktionen} in gewissen
  zyklischen {F{\"a}llen}.
\newblock {\em Journal f{\"u}r die reine und angewandte Mathematik},
  172:151--182, 1935.

\bibitem{demoura2021lean4}
Leonardo de~Moura and Sebastian Ullrich.
\newblock The {Lean~4} theorem prover and programming language.
\newblock In {\em Automated Deduction -- CADE 28}, volume 12699 of {\em Lecture
  Notes in Computer Science}, pages 625--635. Springer, 2021.

\bibitem{kedlaya2001counting}
Kiran~S. Kedlaya.
\newblock Counting points on hyperelliptic curves using {Monsky--Washnitzer}
  cohomology.
\newblock {\em Journal of the Ramanujan Mathematical Society}, 16(4):323--338,
  2001.

\bibitem{khurimakdisi2012moduli}
Kamal Khuri-Makdisi.
\newblock Moduli interpretation of {Eisenstein} series.
\newblock {\em International Journal of Number Theory}, 8(3):715--748, 2012.

\bibitem{lebesgue1869}
Victor-Am{\'e}d{\'e}e Lebesgue.
\newblock Note sur quelques {\'e}quations ind{\'e}termin{\'e}es.
\newblock {\em Nouvelles Annales de Math{\'e}matiques}, 8:452--456, 1869.

\bibitem{li2019newton}
Wanlin Li, Elena Mantovan, Rachel Pries, and Yunqing Tang.
\newblock Newton polygons of cyclic covers of the projective line branched at
  three points.
\newblock In {\em Research Directions in Number Theory: Women in Numbers IV},
  volume~19 of {\em Association for Women in Mathematics Series}, pages
  115--132. Springer, 2019.
\newblock See p.~11 of arXiv:1805.04598.

\bibitem{mascot2022moduli}
Nicolas Mascot.
\newblock Moduli-friendly {Eisenstein} series over the $p$-adics and the
  computation of modular {Galois} representations.
\newblock {\em Research in Number Theory}, 8(4):Paper No.~72, 2022.
\newblock See Proposition~4.3.1; arXiv:2002.07577.

\bibitem{mazur1991padic}
Barry Mazur and John Tate.
\newblock The $p$-adic sigma function.
\newblock {\em Duke Mathematical Journal}, 62(3):663--688, 1991.

\bibitem{milnor2006lattes}
John Milnor.
\newblock On {Latt{\`e}s} maps.
\newblock In {\em Dynamics on the Riemann Sphere: A Bodil Branner Volume},
  pages 9--43. European Mathematical Society, 2006.

\bibitem{mumford1966equations}
David Mumford.
\newblock On the equations defining abelian varieties. {I}.
\newblock {\em Inventiones Mathematicae}, 1(4):287--354, 1966.

\bibitem{ogg1967elliptic}
Andrew~P. Ogg.
\newblock Elliptic curves and wild ramification.
\newblock {\em American Journal of Mathematics}, 89(1):1--21, 1967.

\bibitem{renes2016complete}
Joost Renes, Craig Costello, and Lejla Batina.
\newblock Complete addition formulas for prime order elliptic curves.
\newblock In {\em Advances in Cryptology -- EUROCRYPT 2016}, volume 9665 of
  {\em Lecture Notes in Computer Science}, pages 403--428. Springer, 2016.

\bibitem{satoh1998fermat}
Takakazu Satoh and Kiyomichi Araki.
\newblock Fermat quotients and the polynomial time discrete log algorithm for
  anomalous elliptic curves.
\newblock {\em Commentarii Mathematici Universitatis Sancti Pauli},
  47(1):81--92, 1998.

\bibitem{silverman1994advanced}
Joseph~H. Silverman.
\newblock {\em Advanced Topics in the Arithmetic of Elliptic Curves}, volume
  151 of {\em Graduate Texts in Mathematics}.
\newblock Springer, 1994.

\bibitem{silverman2000xedni}
Joseph~H. Silverman.
\newblock The xedni calculus and the elliptic curve discrete logarithm problem.
\newblock {\em Designs, Codes and Cryptography}, 20(1):5--40, 2000.

\bibitem{silverman2009arithmetic}
Joseph~H. Silverman.
\newblock {\em The Arithmetic of Elliptic Curves}, volume 106 of {\em Graduate
  Texts in Mathematics}.
\newblock Springer, 2 edition, 2009.

\bibitem{smart1999discrete}
Nigel~P. Smart.
\newblock The discrete logarithm problem on elliptic curves of trace one.
\newblock {\em Journal of Cryptology}, 12(3):193--196, 1999.

\bibitem{tate1975algorithm}
John Tate.
\newblock Algorithm for determining the type of a singular fiber in an elliptic
  pencil.
\newblock In {\em Modular Functions of One Variable IV}, volume 476 of {\em
  Lecture Notes in Mathematics}, pages 33--52. Springer, 1975.

\bibitem{vidunas2008transformations}
Raimundas Vid{\=u}nas.
\newblock Transformations of hypergeometric elliptic integrals.
\newblock arXiv:0811.4641 [math.CA], 2008.
\newblock See Section~3.

\end{thebibliography}

\end{document}